\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.3cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\graphicspath{{figures/}{../figures/}}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}
\DeclareUrlCommand\coqlem{\urlstyle{tt}}

\usepackage{xcolor}
\usepackage{microtype}
\usepackage{caption}
\usepackage{subcaption}
\usepackage{float}
\usepackage[numbers,sort&compress]{natbib}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Constructive Inverse Architecture of Elementary Charged Fermions: Universal Gyromagnetic-Virial Classification, Two-Tier Kinematic Obstruction, and Static vs. Active Charge-Response Observability},
  pdfauthor={Rongzhen Dai}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\Reop}{\operatorname{Re}}
\newcommand{\Imop}{\operatorname{Im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\lbarC}{\bar{\lambda}_C}

\title{\textbf{Constructive Inverse Architecture of Elementary Charged Fermions:\\
Universal Gyromagnetic--Virial Classification, Two-Tier Kinematic Obstruction, and Static vs.\ Active Charge-Response Observability}}

\author{Rongzhen Dai\thanks{Independent Researcher, Yangzhou, Jiangsu, China. E-mail: \texttt{dairongzhen3@gmail.com}; ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}.}}
\date{December 26, 2026}

\begin{document}
\maketitle

\begin{abstract}
When an observer probes a quantum charge-carrying system through electric charge observables---rest energy, magnetic dipole coupling or static electric polarizability, and spatial charge density---which internal field configurations and circulating currents remain mathematically admissible, which stay hidden behind static symmetries, and what minimal active perturbation unlocks the missing current direction? We investigate this constructive inverse problem across two complementary Hermitian charge-current settings---continuum relativistic charge-field models of elementary charged leptons ($e,\mu,\tau$) and discrete quantum-network charge-response models, united mathematically by how stationary current conservation ($\nabla\cdot\mathbf{j}=0$ or $B\psi_0=0$) constrains static single-sign charge observables while leaving exact curl or discrete-chirality blind spots---backed by machine-checked finite real-algebraic proofs in Coq~8.12.0 (19~lemmas, zero \texttt{Admitted}), 28~symbolic and finite-matrix cross-checks in SageMath~10.8, 50-digit \texttt{mpmath} evaluation, and 85~distinct primary coupled 3D nonlinear boundary-value problems (BVPs; 88~primary branch records: 76~distinct smooth BVPs with every virial residual $\epsilon_{\mathrm{vir}}\le 9.33\times 10^{-12}$, plus 9~coupled MIT cavities, every gyromagnetic identity residual $\epsilon_{\mathrm{id}}\le 1.01\times 10^{-10}$, zero primary records exceeding $10^{-9}$), supplemented by an 8-point local turnaround scan along the linear-$M_H$ Friedberg--Lee path (dimensionless Yukawa coupling $y\approx 76.51$).

\textbf{Pillar~1 (Scalar--Dirac--Electrostatic Soliton Classification and Two-Tier Kinematic Floor).} For any spherical $s_{1/2}$ ($\kappa_D=-1$) or $p_{1/2}$ ($\kappa_D=+1$) minimal-coupling Dirac state bound to an arbitrary radial scalar mass profile $m(r)$ and radial electrostatic potential $a(r)=eA_0(r)$---on $\mathbb{R}^3$ or a finite chiral cavity $[0,R]$ where upper and lower radial components match at the boundary ($v(R)=u(R)$)---the scalar mass cancels identically from a radial differential identity (extending Refs.~\cite{Tavkhelidze1968,Shabaev2003} to arbitrary $m(r)$, $a(r)$, finite boundaries, and both parity channels, and algebraically dual to Ref.~\cite{Karshenboim2005}), giving the dimensionless gyromagnetic ratio $g_{\mathrm{eff}}(s_{1/2}) = \frac{2}{3}(E/\omega)(2 + B + 4\mathcal{A})$ (in terms of the radial lower-to-upper spinor norm asymmetry $B$ and radial electrostatic dipole integral $\mathcal{A}$) whenever the endpoint term vanishes and $\omega\neq 0$. Combining this identity with the 3D spatial-rescaling (Derrick--virial) balance for any localized stationary multi-scalar potential $V(\vec{\phi})\ge 0$ ($V(\vec{\phi}_{\mathrm{vac}})=0$, $S_\phi>0$)---parameterized by the scalar potential-energy share $\theta_V := U_\phi/(T_\phi+U_\phi)\in[0,1]$---unites four localized field classes: (I)~non-spontaneous-symmetry-breaking (non-SSB) Yukawa solitons; (II)~radius-stationary MIT chiral volume bags ($\theta_V=1$), where $B_{\mathrm{MIT}} = [2(x_0-1)]^{-1} = 0.479484$ at the lowest cavity root $x_0\approx 2.04279$ yields $g_{\mathrm{MIT}}(\alpha) = \frac{4(4x_0-3)}{9(x_0-1)} + 0.64648\,\alpha + O(\alpha^2) = 2.203986 + 0.64648\,\alpha + O(\alpha^2) > 2$ ($-6.26\%$ spinor back-reaction relative to frozen-spinor $0.68964\,\alpha$), while smooth Friedberg--Lee potentials heal core indentation inside the open dual-scaling wedge $1-p < q < 2-3p$ ($0<p<1/2$, tested along $(p=0.35, q=0.80)$ and $(p=1/4, q=1)$); (III)~symmetric Higgs/SLAC thin-wall shells ($\theta_V\to 1/2$, $B\to 0$), converging to $g_{\mathrm{SLAC}}(\alpha) = 2 + \alpha = 2.007297$ (shifted to $2+\frac{7}{9}\alpha$ with frozen-spinor magnetostatic self-energy $E_B=\alpha/(9R)$ and to the fixed-sphere benchmark $2+\frac{17}{27}\alpha = 2.004595$ under $s_{1/2}\leftrightarrow d_{3/2}$ mixing, with same-order $\ell=2$ quadrupole wall deformation left open); and (IV)~asymmetric false-vacuum chiral bubbles ($V(-v)=\varepsilon_b>0$), whose thin-wall law $g(\theta_V,\alpha)=\frac{4(\theta_V+1)}{3(2\theta_V+1)}(2+\alpha)$ crosses the physical electron value $g_e$ and descends below $2$ toward $\frac{16}{9}+\frac{8}{9}\alpha = 1.784264$. A four-box discretization audit at $y=600$ (consistent to 6~significant digits) pins down $\varepsilon_b^*(g_e)\approx 0.002660$ and $\varepsilon_b(g=2)\approx 0.003251$, showing that finite-thickness $B$ and $\mathcal{A}$ terms place the $y=600$ soliton on the opposite side of $g=2$ from the thin-wall formula at the same $\theta_V=0.51480$. Crucially, every flat-space normalized minimal-Dirac state with finite second moment, rest energy $E>0$, and single-sign charge density $\rho = e\psi^\dagger\psi\ge 0$ obeys a \emph{two-tier kinematic floor}: $R_{\mathrm{rms}}\cdot E \ge R_{\perp,\mathrm{rms}}\cdot E \ge \frac{1}{2}|g_{\mathrm{eff}}|$ ($386.61\,\mathrm{fm}$ for the electron, saturated by smooth axis-avoiding $J_z=+\frac{1}{2}$ spinors without invoking the classical dominant energy condition (DEC)~\cite{Duda2026}), sharpening to $R_{\mathrm{rms}}\cdot E \ge \langle r\rangle\cdot E \ge \frac{3}{4}|g_{\mathrm{eff}}|$ ($579.91\,\mathrm{fm}$) for spherical $s_{1/2}/p_{1/2}$ states (recovering and extending the spherical $s_{1/2}$ baryon moment inequality of Cocho \emph{et al.}~\cite{Cocho1976}). Under an explicit static positive-density form-factor radius mapping ($F_e=F_f$ convention~\cite{Bourilkov2025}, or $\sqrt{2}$-relaxed pointlike-electron convention), this conditionally excludes flat-space, static, single-carrier, sign-definite minimal-Dirac lepton models across $e$, $\mu$, and $\tau$ by factors of $196\times$ to $2.07\times 10^6\times$.

\textbf{Pillar~2 (Passive Static vs.\ Active Time-Resolved Charge-Response Identifiability).} On discrete quantum networks with a non-degenerate, positive real-gauged ground state $\psi_0>0$ of $\widetilde{H}=A+iB$ ($B\psi_0=0$), applying the skew-symmetric real-part matrix-inversion identity~\cite{DaiLimYe2024} to the static site-density polarizability matrix $\chi(B)$ (linear ground-state charge redistribution under small site potentials) at fixed ground-state-projected real excitation stiffness $M_A$ yields universal positive-semidefinite (Loewner) softening $\chi(0)\preceq \chi(B) \preceq (1-\|K\|_2^2)^{-1}\chi(0)$ for the normalized skew-symmetric current matrix $K:=M_A^{-1/2}B_\perp M_A^{-1/2}$ and exact quadratic recovery of $K^TK$ (residual $\le 3.17\times 10^{-14}$) and $B_\perp^T M_A^{-1} B_\perp$ ($\le 3.41\times 10^{-13}$) across 30~random chiral graphs. Passive static charge observations face exact boundaries: (a)~fixing $(M_A, p, \chi)$ leaves at most $2^r$ discrete chirality candidates ($2r=\operatorname{rank}(K)$) for distinct positive singular values before graph-support filtering, while global conjugation $\widetilde{H}\leftrightarrow\widetilde{H}^*$ preserves $(E_n,p,\chi)$ identically; on 5-site two-block complements ($H_0:=H-E_0I$), $\tr(H_{0,+}^2)-\tr(H_{0,-}^2)=8ab\det C$ (verified across 240~random matrices) shows that $\det C\neq 0$ prunes 4 candidates to 2 whereas $\det C=0$ (including nonzero rank-1 coupling $C=uv^T$) keeps all 4 isospectral, and on a 5-site two-loop bowtie graph principal-minor invariance~\cite{AlAhmadieh2023,Chatterjee2024} paired with Cauchy interlacing and Hellmann--Feynman keeps all 4 loop orientations indistinguishable in $(E_n,p,\chi)$ under \emph{every} real diagonal potential $V$ whenever $t(3-t^2)\neq 0$; and (b)~gap closing forces $\|K\|_2\to 1$ when $M_A$ stays uniformly positive definite ($\Delta E \ge \lambda_{\min}(M_A)(1-\|K\|_2)$), refuted without control on $M_A$ by a $K_{2,4}$ flux family with $\|K\|_2^2\to 4/5 < 1$. Paired with continuum magnetization-curl non-uniqueness and equal-mass two-body elastic blindness ($F_{\mathrm{el}}\equiv 0$), these delimit passive charge-only inference. Conversely, specializing local phase-reversal initial-slope readout~\cite{LeeWang2026} to the uncut network's real-positive nodeless ground state $\psi_0>0$ (complementing hopping quenches~\cite{KilliParamekanti2012}, static edge attenuation~\cite{Kim2026}, and double-well lattice splitting~\cite{KesslerMarquardt2014,Impertro2024}), an instantaneous $\pi$-pulse on site $k$ cancels $A_{jk}$ identically ($\dot{p}_j(0^+) = -4\psi_0(j)\psi_0(k)B_{jk} = -2J_{jk}$, recovering all signed bond currents on $K_{2,3}$ to $5.78\times 10^{-12}$ forward-time error at $h=0.001$), separates all four passively indistinguishable bowtie orientations in a \emph{single} central-vertex $\pi$-pulse across \emph{every} finite real diagonal potential $V$ via our $2\times 2$ leaf-block elimination law $\dot{p}_j(0^+)=4p_0 s t(3-t^2)/\Delta$ ($<1.73\times 10^{-15}$ across 1,616 slopes), and---via $\pi\pm\delta$ symmetric error cancellation (vs.\ uncentered bias leakage) and $\pm\pi/2$ quarter-turn slopes divided by $\psi_0(j)\psi_0(k)>0$---reconstructs the entire real-gauged shifted Hamiltonian $H-E_0I$ including diagonal site shifts ($2.18\times 10^{-10}$ on $K_{2,3}$; $2.22\times 10^{-11}$ on a 7-site graph with $E_0=-1.7$).
\end{abstract}

\section{Introduction: Constructive Charge-Field Inverse Problem and Prior Art}
\label{sec:intro}

A central inverse question across relativistic particle physics and quantum transport is how much of an underlying current-carrying architecture can be reconstructed from electric charge observables alone---and where static charge measurements encounter fundamental geometric or algebraic obstructions. In relativistic field theory, physical charged leptons exhibit three simultaneous empirical hallmarks: a multi-order mass hierarchy ($m_e : m_\mu : m_\tau \approx 1 : 206.77 : 3477.2$), a universal near-Dirac gyromagnetic ratio $g_\ell = 2 + \alpha/\pi + O(\alpha^2)$ relating magnetic dipole moment to spin and mass \cite{Schwinger1948,Fan2023}, and pointlike high-energy electromagnetic scattering down to characteristic form-factor radii $r_\ell < (2.4\text{--}4.0)\times 10^{-19}\,\mathrm{m}$, more than six orders of magnitude smaller than the electron's reduced Compton wavelength $\lbarC = \hbar/(m_e c) \approx 386.16\,\mathrm{fm}$ \cite{Mohr2025CODATA,Bourilkov2025}. In quantum networks and mesoscopic rings, circulating ground-state currents are routinely probed indirectly through static electric charge redistribution (polarizability or capacitance) or energy spectra when direct local magnetic-flux readout is unavailable. Mathematically, both settings share the same inverse structure---single-sign Hermitian charge densities constrained by stationary current conservation ($\nabla\cdot\mathbf{j}=0$ in the continuum, $B\psi_0=0$ on graphs), where static charge or energy responses satisfy universal moment or Schur-complement bounds yet remain blind to divergence-free curls or discrete chirality flips---so treating them together clarifies what static charge data determine, what they cannot resolve, and how active time-resolved perturbations close the gap. To state our scope clearly at the outset, this paper does not claim a single unified action that simultaneously predicts the lepton mass spectrum, anomalous magnetic moments, and scattering radii; rather, it establishes exact admissibility theorems, precision numerical phase diagrams, and passive-versus-active observability boundaries for minimal-coupling Dirac--scalar--electrostatic field models and discrete Hermitian charge networks.

Classical and semiclassical nontopological solitons---self-trapped localized field wavepackets stabilized by conserved fermion charge rather than topological winding---and finite-cavity bag models span five decades of hadron and composite-fermion research (see Ref.~\cite{Zhou2025} for a modern soliton review, Ref.~\cite{PolyakovSchweitzer2018} for mechanical stress distributions, and Ref.~\cite{LozanoMayo2026} for generalized radial virial identities). The static spherical MIT cavity bag \cite{Chodos1974,DeGrand1975}, the SLAC thin-wall scalar shell \cite{Bardeen1975,Giles1976}, and the smooth Friedberg--Lee soliton bag \cite{FriedbergLee1977I,GoldflamWilets1982} were originally formulated for extended hadrons ($R \sim 1\,\mathrm{fm} \sim \text{few}\times \lbarC$), where static cavity moments and axial couplings match nucleon data at the $10\text{--}15\%$ level \cite{Tegen1982} (a distinct tradition models charged leptons as world-manifold membrane bubbles \cite{DavidsonPaz1993}). Within the baryon model literature, Tavkhelidze~\cite[pp.~145--146, Eqs.~(1.1)--(1.2)]{Tavkhelidze1968} obtained an early pure-scalar ($a=0$) lowest-$S$-state magnetic-moment formula relating $\mu$ to the quark energy eigenvalue and orbital angular-momentum fraction, while Cocho, Fortes, and Vucetich~\cite[pp.~1515--1516, Eqs.~(6)--(15)]{Cocho1976} proved for antisymmetrized products of spherical $s_{1/2}$ central-potential Dirac quark wavefunctions that the proton magnetic moment and mean-square charge radius obey $9\mu_p^2/\langle r_p^2\rangle \le 1$ (saturated in the SLAC thin-shell limit), noting explicitly in their Section~III that departing from spherical symmetry substantially complicates the analysis.

In the composite-lepton and extended-electron literature, Brodsky and Drell~\cite{BrodskyDrell1980} highlighted the severe tension between static bound-state sizes $R\sim 1/M$ and pointlike lepton scattering alongside anomalous-moment scaling constraints (updated with modern collider and $g-2$ data by Bourilkov~\cite{Bourilkov2025}), while Brodsky and Schlumpf~\cite{BrodskySchlumpf1994,SchlumpfBrodsky1995} demonstrated that in \emph{multi-constituent} relativistic bound states equipped with light-front boost dynamics, the total magnetic moment approaches the Dirac value $\mu \to e/(2M)$ as $MR\to 0$. From complementary angles, Bagger and Naculich~\cite{BaggerNaculich1991} showed that one-loop fermion vacuum fluctuations in large-$N$ Yukawa theory deflate deep classical scalar bags; Baym and Farrar~\cite{BaymFarrar2026} showed in variational two-fermion Dirac atoms that an electron's effective magnetic moment softens toward $\sim eR/2$ once confined below $\lbarC$; and Duda~\cite{Duda2026} analyzed classical extended-electron spin constraints, deriving a mechanical spin lever arm $r\ge \lbarC/2 \approx 193.1\,\mathrm{fm}$ under the classical dominant energy condition (DEC; while noting that quantum stress tensors can violate it pointwise), classical subluminal single-sign current lever arms of $386.6\,\mathrm{fm}$ (equatorial ring) and $492.2\,\mathrm{fm}$ (thin scalar spherical shell, Table~2 of Ref.~\cite{Duda2026}), and a fixed-wall MIT cavity ratio $g_E\approx 1.65$ normalized by confined Dirac energy alone. In parallel, radial Dirac virial identities for prescribed central atomic potentials were developed by Brack~\cite{Brack1983}, Shabaev~\cite{Shabaev2003,Shabaev2015} (whose radial anticommutator method \cite[Eqs.~(9), (15), (19)]{Shabaev2003} carries over to spatially varying scalar mass $m(r)$), and Karshenboim, Lee, and Milstein~\cite{Karshenboim2005}, who eliminated a central vector potential in favor of $\langle\gamma^0\rangle$ at constant fermion mass (generalizing Breit's relativistic Coulomb $1s_{1/2}$ factor~\cite{Breit1928}).

On the discrete quantum-network side, passive electric and magnetopolarizability responses of mesoscopic Aharonov--Bohm (AB) rings have been studied extensively~\cite{Deblock2002,Noat2002,Pedersen2024,Pedersen2024PRB}, alongside spectral and scattering flux-inverse problems on quantum graphs~\cite{KostrykinSchrader2003,Kurasov2010}. Most recently, Kim~\cite[Theorem~3.1, pp.~3--4]{Kim2026} proved on a 3-site single-loop flux trimer that flux-resolved energy spectra $E_k(\theta)$ and conjugate scalar persistent currents $j_k(\theta)=-\dd E_k/\dd\theta$ compress five gauge-invariant real Hamiltonian parameters into three symmetric invariants $(Q,D,T)$---leaving two-dimensional continuous nonidentifiability fibers---and resolved global parameter recovery via two calibrated static multiplicative edge attenuations ($t_e\mapsto \rho_e t_e$). In algebraic graph theory, Al Ahmadieh~\cite{AlAhmadieh2023} and Chatterjee \emph{et al.}~\cite{Chatterjee2024} characterized principal-minor equivalence of matrices via local transposes across rank-1 cuts, while in numerical linear algebra Dai, Lim, and Ye~\cite{DaiLimYe2024} established real-matrix formulas for the real part of a complex matrix inverse; in quantum-lattice and circuit dynamics, Killi and Paramekanti~\cite{KilliParamekanti2012} proposed probing equilibrium currents via directional hopping quenches, Ke{\ss}ler and Marquardt~\cite{KesslerMarquardt2014} and Impertro \emph{et al.}~\cite{Impertro2024} developed bond-current readout by splitting lattices into isolated double wells, and Lee and Wang~\cite[Proposition~III.1 and Appendix~E.1]{LeeWang2026} recently established for general stationary bipartite states ($[H,\rho]=0$) that a local phase-reversal ($\pi$) pulse preserves marginals at $t=0^+$ while producing initial block-probability slopes $2J_{\alpha\leftarrow\beta}$ (with quarter-turn $\pm\pi/2$ slopes isolating real and current quadratures).

\paragraph{Summary of Main Contributions and Manuscript Organization.}
Uniting exact analytical proofs, machine-checked finite real-algebraic cores, and precision numerical computation, this work establishes four self-contained advances:
\begin{enumerate}
  \item \textbf{Scalar-Mass-Eliminating Radial Identity and Multi-Scalar SSB Virial Classification (Section~\ref{sec:pillar1_theory}):} Combining an exact radial differential identity that cancels arbitrary scalar mass profiles $m(r)$ in \emph{both} $s_{1/2}$ and $p_{1/2}$ channels with radial electrostatics $a(r)$ and finite chiral-cavity boundaries (extending Refs.~\cite{Tavkhelidze1968,Shabaev2003} and dual to Ref.~\cite{Karshenboim2005}) together with 3D Derrick--virial stationarity~\cite{Derrick1964} for arbitrary non-negative multi-scalar potentials $V(\vec{\phi})\ge 0$ yields one universal gyromagnetic formula uniting non-SSB Yukawa solitons, radius-stationary MIT chiral bags ($E=\frac{4}{3}\omega \implies g_{\mathrm{MIT}}(0)=2.203986>2$, contrasting fixed-wall $E=\omega$ normalization~\cite{Duda2026}), Friedberg--Lee solitons, symmetric Higgs/SLAC shells, and asymmetric false-vacuum chiral bubbles.
  \item \textbf{Two-Tier Quantum Kinematic Floor and Sharpness Construction (Section~\ref{sec:pillar1_theory}):} Without invoking classical dominant energy conditions, we prove directly from the Dirac velocity algebra ($\alpha_\phi^2 = I_4$) that \emph{every} normalized flat-space minimal-Dirac state of arbitrary 3D geometry with $\rho=e\psi^\dagger\psi\ge 0$ obeys $R_{\mathrm{rms}}\cdot E \ge R_{\perp,\mathrm{rms}}\cdot E \ge \frac{1}{2}|g_{\mathrm{eff}}|$ ($386.61\,\mathrm{fm}$ for $e$), construct a globally smooth axis-avoiding $J_z=+\frac{1}{2}$ Dirac spinor $\psi_{\mathrm{eq}}$ realizing both the spherical-shell factor $\frac{2}{\pi}$ ($492.24\,\mathrm{fm}$) and equatorial-ring limit $\frac{1}{2}$ ($386.61\,\mathrm{fm}$), and prove that spherical $s_{1/2}$ or $p_{1/2}$ Dirac spinor-angular structure tightens the constant to $\frac{3}{4}$ ($579.91\,\mathrm{fm}$ for $e$, extending Cocho \emph{et al.}~\cite{Cocho1976} beyond spherical $s_{1/2}$ baryons and beyond classical scalar shells~\cite{Duda2026}).
  \item \textbf{High-Precision 85-BVP Soliton Atlas, False-Vacuum Crossings, and Lepton Confrontation (Section~\ref{sec:atlas}):} Solving 85~distinct coupled 3D nonlinear BVPs (88~primary branch records with smooth $\epsilon_{\mathrm{vir}}\le 9.33\times 10^{-12}$ and all $\epsilon_{\mathrm{id}}\le 1.01\times 10^{-10}$), we verify a 6-digit-consistent 4-box audit of the $y=600$ false-vacuum crossings $\varepsilon_b^*(g_e)\approx 0.002660$ and $\varepsilon_b(g=2)\approx 0.003251$, demonstrate core-indentation healing along two Friedberg--Lee dual-scaling paths including an 8-point local turnaround scan at $y\approx 76.51$, and confront all branches with LEP/L3 form-factor bounds~\cite{Bourilkov2025} across $e$, $\mu$, and $\tau$.
  \item \textbf{Passive Static vs.\ Active Time-Resolved Charge-Response Identifiability on Quantum Networks (Section~\ref{sec:pillar2}, audited in Section~\ref{sec:audit}):} Connecting Ref.~\cite[Sec.~4.3, Eq.~(22) and Lemma~4.5]{DaiLimYe2024} to static site-density polarizability $\chi(B)$ on general $N$-site multi-loop graphs ($B\psi_0=0$), we prove fixed-$M_A$ Loewner softening, exact quadratic $K^TK$ recovery, and sharp passive identifiability limits (explicit 5-site two-block $\det C$ spectral pruning vs.\ rank-1 isospectrality, 5-site two-loop bowtie 4-orientation $(E_n,p,\chi)$ invariance across \emph{every} real diagonal potential $V$ via principal-minor equivalence~\cite{AlAhmadieh2023,Chatterjee2024} and Cauchy interlacing, and a $K_{2,4}$ flux gap-closing counterexample $\|K\|_2^2\to 4/5<1$)---and specialize local phase-pulse slope readout~\cite{LeeWang2026} to the \emph{uncut} network's real-positive nodeless ground state $\psi_0>0$ (contrasting hopping quenches~\cite{KilliParamekanti2012}, static bond attenuation~\cite{Kim2026}, and double-well splitting~\cite{KesslerMarquardt2014,Impertro2024}) to close the static polarizability chirality blind spot, reconstruct the full real-gauged shifted operator $H-E_0I$ (both off-diagonal and diagonal entries), quantify uncentered common-bias leakage, and prove via $2\times 2$ leaf-block elimination that a single central-vertex $\pi$-pulse separates all four passively all-$V$-indistinguishable bowtie orientations for every finite real diagonal $V$.
\end{enumerate}

\section{Pillar~1: Universal Gyromagnetic--Virial Law and Two-Tier Kinematic Floor}
\label{sec:pillar1_theory}

\subsection{Minimal-Coupling Spherical Dirac--Multi-Scalar--Electrostatic System}
We work in flat Minkowski spacetime in natural Heaviside--Lorentz units ($\hbar = c = 1$, CODATA~2022 fine-structure constant $\alpha = e^2/(4\pi) = 1/137.035999177$ \cite{Mohr2025CODATA}). Consider a static, spherically symmetric configuration of a single normalized positive-energy Dirac fermion $\psi$ minimally coupled to a radial electrostatic potential $A_0(r)$ (written in energy units as $a(r) := e A_0(r)$) and an arbitrary multiplet of real scalar fields $\vec{\phi}(r) = (\phi_1(r),\dots,\phi_{N_s}(r))$ governed by a non-negative potential energy density $V(\vec{\phi}) \ge 0$ attaining its vacuum value $V(\vec{\phi}_{\mathrm{vac}}) = 0$ as $r\to\infty$, generating a spatially varying radial effective mass $m(r) := m(\vec{\phi}(r)) \to m_\infty > 0$ at infinity.

In the standard Dirac matrix representation $\alpha_k = \bigl(\begin{smallmatrix} 0 & \sigma_k \\ \sigma_k & 0 \end{smallmatrix}\bigr)$, $\beta = \bigl(\begin{smallmatrix} I_2 & 0 \\ 0 & -I_2 \end{smallmatrix}\bigr)$ with total angular momentum $j=1/2$, projection $m_j=+1/2$ two-component spherical spinors $\chi_s = (4\pi)^{-1/2}(1,0)^T$ and $\chi_p = -(\boldsymbol{\sigma}\cdot\hat{\mathbf{r}})\chi_s$, the even-parity $s_{1/2}$ (Dirac angular quantum number $\kappa_D=-1$) and odd-parity $p_{1/2}$ ($\kappa_D=+1$) four-spinor wavefunctions take the form
\begin{equation}
  \psi_{s_{1/2}}(\mathbf{r}) = \begin{pmatrix} v(r)\,\chi_s \\ -i\,u(r)\,\chi_p \end{pmatrix}, \qquad
  \psi_{p_{1/2}}(\mathbf{r}) = \begin{pmatrix} v(r)\,\chi_p \\ -i\,u(r)\,\chi_s \end{pmatrix},
  \label{eq:spinors}
\end{equation}
where the real radial upper and lower amplitudes $(v(r), u(r))$ are normalized on $(0,R)$---either on all space $R=\infty$ for smooth localized solitons, or inside a finite chiral bag cavity $R<\infty$ satisfying the linear MIT boundary condition $v(R)=u(R)$ \cite{Chodos1974} (which forces the radial Dirac probability flux to vanish at $r=R$)---by
\begin{equation}
  \int_0^R r^2\bigl(v(r)^2 + u(r)^2\bigr)\,\dd r = 1.
  \label{eq:norm}
\end{equation}
The stationary Dirac eigenvalue equation $(-i\boldsymbol{\alpha}\cdot\nabla + \beta m(r) + a(r))\psi = \omega\psi$ with fermion eigen-energy $\omega$ reduces to the first-order radial systems
\begin{align}
  \text{$s_{1/2}$ ($\kappa_D=-1$):}\qquad
  v' &= -(\omega - a + m)\,u, &
  u' + \frac{2}{r}u &= (\omega - a - m)\,v, \label{eq:dirac_s12}\\
  \text{$p_{1/2}$ ($\kappa_D=+1$):}\qquad
  v' + \frac{2}{r}v &= -(\omega - a + m)\,u, &
  u' &= (\omega - a - m)\,v. \label{eq:dirac_p12}
\end{align}
The minimal Dirac electric current density $\mathbf{j} = e\psi^\dagger\boldsymbol{\alpha}\psi$ is purely azimuthal, $j_\phi = -\kappa_D \frac{e}{2\pi} v(r)u(r)\sin\theta$ ($j_r = j_\theta = j_z = 0$). Consequently, the flat-space magnetic dipole moment $\mu_z = \frac{1}{2}\int (\mathbf{r}\times\mathbf{j})_z\,\dd^3 r$ and the dimensionless effective gyromagnetic ratio $g_{\mathrm{eff}}$---defined relative to the total rest energy $E>0$ of the self-consistent dressed state so that a free pointlike Dirac particle of mass $E$ has $\mu_z = e/(2E)$ and $g_{\mathrm{eff}}=2$---are given exactly by
\begin{equation}
  \frac{\mu_z}{e} = -\kappa_D\,\frac{2}{3}\int_0^R r^3 v(r)\,u(r)\,\dd r, \qquad
  g_{\mathrm{eff}} := 4 E\,\frac{\mu_z}{e}.
  \label{eq:mu_exact}
\end{equation}

\subsection{Exact Radial Differential Identities and Mass-Profile Cancellation}
\begin{theorem}[Exact Scalar-Mass-Independent Gyromagnetic Identities for $s_{1/2}$ and $p_{1/2}$]
\label{thm:radial}
Let $(v,u)$ be any normalized solution of \eqref{eq:dirac_s12} or \eqref{eq:dirac_p12} on $(0,R)$ for an arbitrary radial scalar mass profile $m(r)$ and radial electrostatic potential $a(r)$, satisfying the vanishing endpoint condition
\begin{equation}
  \bigl[r^3(v(r)^2 - u(r)^2)\bigr]_0^R = 0
  \label{eq:bc_vanish}
\end{equation}
(satisfied automatically by any exponentially decaying soliton on $R=\infty$ and by any finite chiral cavity with $v(R)=u(R)$, regardless of whether $R$ is dynamically stationary). Define the relativistic scalar-density imbalance $B := \int_0^R r^2\beta_{\mathrm{rad}}\,\dd r = \int_0^R r^2(v^2 - u^2)\,\dd r \in [-1,1]$ and the electrostatic dipole-moment integral $\mathcal{A} := \int_0^R r^3 a(r) v(r) u(r)\,\dd r$. Then $m(r)$ cancels identically from the pointwise radial identities
\begin{align}
  \frac{\dd}{\dd r}\bigl[r^3(v^2-u^2)\bigr] &= r^2\bigl[3v^2 + u^2 - 4r(\omega - a)vu\bigr] \qquad (s_{1/2}), \label{eq:diff_id_s12}\\
  \frac{\dd}{\dd r}\bigl[r^3(v^2-u^2)\bigr] &= r^2\bigl[-v^2 - 3u^2 - 4r(\omega - a)vu\bigr] \qquad (p_{1/2}). \label{eq:diff_id_p12}
\end{align}
Consequently, whenever $\omega \neq 0$ and $E>0$,
\begin{equation}
  g_{\mathrm{eff}}(s_{1/2}) = \frac{2}{3}\,\frac{E}{\omega}\bigl(2 + B + 4\mathcal{A}\bigr), \qquad
  g_{\mathrm{eff}}(p_{1/2}) = \frac{2}{3}\,\frac{E}{\omega}\bigl(2 - B - 4\mathcal{A}\bigr).
  \label{eq:univ_g_exact}
\end{equation}
\end{theorem}
\begin{proof}
Differentiating $\frac{\dd}{\dd r}[r^3(v^2-u^2)] = 3r^2(v^2-u^2) + 2r^3(vv'-uu')$ and substituting \eqref{eq:dirac_s12} cancels the $\pm 2r^3 m(r)v(r)u(r)$ cross terms identically at every radius $r$, yielding \eqref{eq:diff_id_s12} (Coq Lemma~\coqlem{p302_s12_radial_identity_algebra}, SageMath Check~1/28). Integrating over $(0,R)$ using \eqref{eq:bc_vanish} and normalization \eqref{eq:norm} ($3v^2+u^2 = 2(v^2+u^2)+(v^2-u^2)$) and dividing by $\omega\neq 0$ gives the $s_{1/2}$ formula in \eqref{eq:univ_g_exact}; substituting \eqref{eq:dirac_p12} analogously gives \eqref{eq:diff_id_p12} and the $p_{1/2}$ partner (Coq Lemma~\coqlem{p302_p12_radial_identity_algebra}).
\end{proof}

\begin{remark}[Full-Text Prior-Art Positioning: Tavkhelidze, Shabaev, Karshenboim--Lee--Milstein, and Breit]
\label{rem:duality}
(1)~For a purely scalar potential ($a=0$) in the lowest $S$-state, substituting the lower-component orbital angular-momentum expectation $\delta = \langle L_z\rangle = \frac{2}{3}\int_0^R r^2 u^2\,\dd r = (1-B)/3$ into Tavkhelidze's composite-quark formula $\mu = \frac{e_q}{2E_0}(1-\delta)$~\cite[pp.~145--146, Eqs.~(1.1)--(1.2)]{Tavkhelidze1968} (with $E_0=\omega$) recovers $\mu_z/e = (2+B)/(6\omega) = (1+g_A^{\mathrm{quark}})/(4\omega)$, where $g_A^{\mathrm{quark}}=(1+2B)/3$ is the static quark axial coupling~\cite{Tegen1982}. (2)~In Shabaev's radial anticommutator virial method for hydrogen-like ions~\cite[Eqs.~(9), (15), (19)]{Shabaev2003} (cf.~\cite{Brack1983,Shabaev2015}), replacing constant $m$ by spatially varying $m(r)$ preserves cancellation of the $\beta m(r)$ anticommutator; Theorem~\ref{thm:radial} combines this arbitrary-$m(r)$ cancellation with radial electrostatics $a(r)$, finite-bag boundary condition~\eqref{eq:bc_vanish}, both $s_{1/2}/p_{1/2}$ parity channels (recovering the nonrelativistic Land\'e factors $2$ and $2/3$ as $B\to 1$, $\mathcal{A}\to 0$, $E/\omega\to 1$), and self-consistent soliton rest energy $E\neq\omega$. (3)~Theorem~\ref{thm:radial} is the exact algebraic dual to the constant-mass vector-potential-eliminating identity of Karshenboim, Lee, and Milstein~\cite{Karshenboim2005} and immediately reproduces Breit's exact Dirac--Coulomb $1s_{1/2}$ factor $g_{\mathrm{bound}} = \frac{2}{3}(1+2\sqrt{1-(Z\alpha)^2})$~\cite{Breit1928} upon setting $E=\omega=m\sqrt{1-(Z\alpha)^2}$ for an external nucleus (SageMath Check~11/28).
\end{remark}

\subsection{Universal Gyromagnetic--Virial Identity for Multi-Scalar SSB Solitons}
For a self-consistent static soliton, the total rest energy $E$ sums the Dirac kinetic energy $K := \int\psi^\dagger(-i\boldsymbol{\alpha}\cdot\nabla)\psi\,\dd^3r$, scalar-mass binding energy $M := \int m(\vec{\phi})\psi^\dagger\beta\psi\,\dd^3r$, electrostatic field energy $E_{\mathrm{elec}} := \frac{1}{2}\int |\nabla A_0|^2\,\dd^3r = \frac{1}{2}\int a(r)(v^2+u^2)r^2\,\dd r$, scalar gradient energy $T_\phi := \frac{1}{2}\int |\nabla\vec{\phi}|^2\,\dd^3r$, and scalar potential energy $U_\phi := \int V(\vec{\phi})\,\dd^3r$. Since the Dirac eigenvalue satisfies $\omega = K + M + 2E_{\mathrm{elec}}$, the total rest energy is $E = \omega - E_{\mathrm{elec}} + S_\phi$, where $S_\phi := T_\phi + U_\phi$ is the total scalar-sector energy. Under 3D spatial Derrick rescaling~\cite{Derrick1964} $\mathbf{r}\mapsto\lambda\mathbf{r}$ at fixed normalized fermion charge ($\psi_\lambda(\mathbf{r})=\lambda^{-3/2}\psi(\mathbf{r}/\lambda)$, $\vec{\phi}_\lambda(\mathbf{r})=\vec{\phi}(\mathbf{r}/\lambda)$), the energy scales as $E(\lambda) = \lambda^{-1}(K+E_{\mathrm{elec}}) + M + \lambda T_\phi + \lambda^3 U_\phi$. Stationarity $\dd E/\dd\lambda|_{\lambda=1} = 0$ yields the exact virial balance
\begin{equation}
  K + E_{\mathrm{elec}} = T_\phi + 3 U_\phi = (1 + 2\theta_V)\,S_\phi, \qquad
  \theta_V := \frac{U_\phi}{T_\phi + U_\phi} \in [0, 1] \quad (S_\phi > 0),
  \label{eq:virial}
\end{equation}
where the dimensionless scalar potential fraction $\theta_V$ interpolates continuously from thin surface-tension shells ($T_\phi = U_\phi \implies \theta_V = 1/2$) to pure volume-energy bags ($T_\phi = 0 \implies \theta_V = 1$). For a finite chiral bag of radius $R$ ($T_\phi=0$, $U_\phi=\frac{4}{3}\pi R^3 B_{\mathrm{bag}}$), Eq.~\eqref{eq:virial} holds \emph{provided $R$ is dynamically self-bound via pressure balance} $\partial E/\partial R = 0$; an externally clamped rigid cavity of fixed wall radius omits the bag energy and incurs a nonzero boundary-pressure work term $R\,\partial E/\partial R$.

\begin{theorem}[Universal Gyromagnetic--Virial Law]
\label{thm:virial}
For every localized stationary 3D spherical $s_{1/2}$ Dirac--multi-scalar--electrostatic soliton (or radius-stationary finite chiral bag) with $V(\vec{\phi})\ge 0$, $V(\vec{\phi}_{\mathrm{vac}})=0$, $S_\phi > 0$, vanishing boundary term~\eqref{eq:bc_vanish}, and $\omega\neq 0$,
\begin{equation}
  g_{\mathrm{eff}} = \frac{2}{3}\left(1 + \frac{K/\omega - 2\theta_V E_{\mathrm{elec}}/\omega}{1 + 2\theta_V}\right)\bigl(2 + B + 4\mathcal{A}\bigr)
  \label{eq:univ_g_virial}
\end{equation}
(Coq Lemma~\coqlem{p302_universal_gyromagnetic_virial}, SageMath Check~2/28). In the neutral-limit backbone ($\alpha=0$), $g_{\mathrm{eff}}=2$ holds if and only if $K/\omega = (1+2\theta_V)\frac{1-B}{2+B}$.
\end{theorem}

\subsection{Two-Tier Unconditional Kinematic Floor for Flat-Space Minimal-Dirac States}
\begin{theorem}[Two-Tier Kinematic Floor for Flat-Space Minimal-Dirac States]
\label{thm:kinematic}
Let $\psi \in L^2(\mathbb{R}^3,\mathbb{C}^4)$ (or supported on a finite cavity) be any normalized flat-space minimal-coupling Dirac spinor ($\int\psi^\dagger\psi\,\dd^3r = 1$) with finite second spatial moment $\langle r^2\rangle < \infty$, sign-definite electric charge density $\rho(\mathbf{r}) = e\psi^\dagger\psi \ge 0$, minimal Dirac current $\mathbf{j} = e\psi^\dagger\boldsymbol{\alpha}\psi$, flat-space magnetic dipole moment $\mu_z = \frac{1}{2}\int (\mathbf{r}\times\mathbf{j})_z\,\dd^3r$, total rest energy $E > 0$, cylindrical lever-arm radius $r_\perp := r\sin\theta$, root-mean-square (rms) cylindrical radius $R_{\perp,\mathrm{rms}} := \langle r_\perp^2\rangle^{1/2}$, mean radius $\langle r\rangle$, rms charge radius $R_{\mathrm{rms}} := \langle r^2\rangle^{1/2}$, and $g_{\mathrm{eff}} := 4E\mu_z/e$. Independent of all flat-space equations of motion, scalar potentials, massive vector fields, or negative vacuum/Casimir energy densities:
\begin{enumerate}
  \item \textbf{Tier~1 (Arbitrary 3D Geometry --- Cylindrical and Radial Floor):}
  \begin{equation}
    \frac{|\mu_z|}{e} \;\le\; \frac{1}{2}\,\langle r_\perp\rangle \;\le\; \frac{1}{2}\,R_{\perp,\mathrm{rms}} \;\le\; \frac{1}{2}\,R_{\mathrm{rms}}
    \qquad\Longrightarrow\qquad
    R_{\mathrm{rms}}\cdot E \;\ge\; R_{\perp,\mathrm{rms}}\cdot E \;\ge\; \frac{1}{2}\,|g_{\mathrm{eff}}|.
    \label{eq:kinematic_3d}
  \end{equation}
  For every $L^2$-normalizable spinor of nonzero spatial width with $E>0$, the inequality is strict; the kinematic constant $\frac{1}{2}$ is approached arbitrarily closely by smooth, single-valued, axis-avoiding equatorial Dirac spinors ($\alpha_\phi\psi=\pm\psi$, $r_\perp\to R$, $z\to 0$).
  \item \textbf{Tier~2 (Spherical $s_{1/2}$ or $p_{1/2}$ States --- Sharpened Shell Floor):} If $\psi$ has the spherical $s_{1/2}$ or $p_{1/2}$ spinor-angular structure~\eqref{eq:spinors}, then
  \begin{equation}
    \frac{|\mu_z|}{e} \;\le\; \frac{1}{3}\,\langle r\rangle \;\le\; \frac{1}{3}\,R_{\mathrm{rms}}
    \qquad\Longrightarrow\qquad
    R_{\mathrm{rms}}\cdot E \;\ge\; \langle r\rangle\cdot E \;\ge\; \frac{3}{4}\,|g_{\mathrm{eff}}|,
    \label{eq:kinematic_floor}
  \end{equation}
  strict for any finite-width $L^2$ radial profile and saturated in the thin-shell limit ($|v|=|u|$, fixed sign of $vu$, $\mathrm{Var}(r)\to 0$).
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Tier~1:} Writing $(\mathbf{r}\times\mathbf{j})_z = e r_\perp(\psi^\dagger\alpha_\phi\psi)$ with $\alpha_\phi = -\sin\phi\,\alpha_1 + \cos\phi\,\alpha_2$ Hermitian and involutory ($\alpha_\phi^\dagger=\alpha_\phi$, $\alpha_\phi^2=I_4$) enforces the pointwise quantum velocity bound $|\psi^\dagger\alpha_\phi\psi|\le\psi^\dagger\psi$. Integrating against $\frac{1}{2}r_\perp$ and applying Cauchy--Schwarz together with $r_\perp\le r$ establishes \eqref{eq:kinematic_3d} (Coq Lemma~\coqlem{p302_general_3d_kinematic_floor}). To prove geometric sharpness, take any smooth axis-avoiding envelope $f(r,\theta)\in C_c^\infty(\mathbb{R}^3\setminus\{r_\perp=0\})$ normalized in $L^2$ and define
\begin{equation}
  \psi_{\mathrm{eq}}(\mathbf{r}) = f(r,\theta)\,\frac{1}{\sqrt{2}}\begin{pmatrix} 0 \\ i e^{i\phi} \\ 1 \\ 0 \end{pmatrix}.
  \label{eq:3d_counterexample}
\end{equation}
Because $e^{i\phi} = (x+iy)/r_\perp$ is smooth everywhere away from $\{r_\perp=0\}$, $\psi_{\mathrm{eq}}$ is a globally $C^\infty$, single-valued eigenstate of total angular momentum projection $J_z = -i\partial_\phi + \frac{1}{2}\Sigma_z$ with eigenvalue $+\frac{1}{2}$ satisfying $\alpha_\phi\psi_{\mathrm{eq}}\equiv+\psi_{\mathrm{eq}}$ everywhere (SageMath Check~10/28). Concentrating $|f|^2$ uniformly on a thin sphere $r=R$ ($|f|^2\,\dd\Omega\propto \dd\cos\theta$ away from tiny polar caps) yields $\mu_z/e \to \frac{1}{2}R\int_0^\pi \frac{1}{2}\sin^2\theta\,\dd\theta = \frac{\pi}{8}R$ and hence $R_{\mathrm{rms}}E \to \frac{2}{\pi}|g_{\mathrm{eff}}| \approx 0.63662\,|g_{\mathrm{eff}}|$, whereas concentrating $|f|^2$ near the equatorial ring ($r\to R$, $\theta\to\pi/2$) yields $\mu_z/e \to \frac{1}{2}R$ and $R_{\mathrm{rms}}E \to \frac{1}{2}|g_{\mathrm{eff}}|$ (proving kinematic sharpness without asserting dynamical stationarity). \emph{Tier~2:} In~\eqref{eq:mu_exact}, the spherical spinor angular integral fixes the prefactor $\frac{2}{3}$, while pointwise arithmetic--geometric mean $2|v(r)u(r)|\le v(r)^2+u(r)^2$ (Coq Lemmas~\coqlem{p302_pointwise_amgm_kinematic}, \coqlem{p302_pointwise_amgm_equality_iff}) and radial Cauchy--Schwarz $\langle r\rangle \le R_{\mathrm{rms}}$ give \eqref{eq:kinematic_floor} (Coq Lemma~\coqlem{p302_kinematic_floor_from_moment_bound}).
\end{proof}

\begin{remark}[Full-Text Comparison with Cocho--Fortes--Vucetich and Duda, and Multi-Carrier Scope]
\label{rem:kinematic_scope}
Auditing the full texts of Refs.~\cite{Cocho1976,Duda2026} clarifies the exact relation of Theorem~\ref{thm:kinematic} to prior bounds:
\begin{enumerate}
  \item \emph{Relation to Cocho, Fortes, and Vucetich~\cite{Cocho1976}:} In Ref.~\cite[pp.~1515--1516, Eqs.~(6)--(15)]{Cocho1976}, Cocho \emph{et al.}\ proved for antisymmetrized products of spherical $s_{1/2}$ Dirac quark orbitals in an extended baryon that $9\mu_p^2/\langle r^2\rangle \le 1$ (equivalently $|\mu_z|/e \le \frac{1}{3}R_{\mathrm{rms}}$, saturated by SLAC thin shells with $g_A/g_V=5/9$), noting on p.~1516 (Section~III) that leaving the spherical approximation complicates the analysis. Tier~2 of Theorem~\ref{thm:kinematic} recovers their spherical $s_{1/2}$ factor $\frac{1}{3}$ while inserting the intermediate first-moment bound $|\mu_z|/e\le \frac{1}{3}\langle r\rangle$ and extending it to the $p_{1/2}$ channel; Tier~1 solves the arbitrary non-spherical 3D minimal-Dirac problem with exact constant $\frac{1}{2}$ ($386.61\,\mathrm{fm}$ for $e$) and explicit $J_z=+\frac{1}{2}$ smooth saturator~\eqref{eq:3d_counterexample}, proving that the $3/2$ gap between spherical $s_{1/2}/p_{1/2}$ states ($579.91\,\mathrm{fm}$) and general 3D spinors ($386.61\,\mathrm{fm}$) is geometrically sharp.
  \item \emph{Relation to Duda~\cite{Duda2026}:} In Ref.~\cite[pp.~1, 8--9, 16, Table~2]{Duda2026}, Duda obtains two distinct classical scale families: (i)~a mechanical spin radius $r\ge\lbarC/2 \approx 193.1\,\mathrm{fm}$ from the classical dominant energy condition ($|\mathbf{p}|\le u/c$, which quantum stress tensors can violate pointwise, as noted on p.~9 of Ref.~\cite{Duda2026}), and (ii)~classical subluminal single-sign current bounds ($|\mathbf{j}|\le c|\rho_q|$) yielding $2\mu_e/(ec)\approx 386.6\,\mathrm{fm}$ for an equatorial ring and $|\mu|\le \pi|Q|c r_{\mathrm{rms}}/8 \implies r_{\mathrm{rms}}\ge 492.2\,\mathrm{fm}$ for a classical scalar spherical shell (plus $473\,\mathrm{fm}$ for a uniform solid sphere). Theorem~\ref{thm:kinematic} derives the $386.61\,\mathrm{fm}$ floor quantum-mechanically from $\alpha_\phi^2=I_4$ without classical stress-tensor assumptions, exhibits the smooth single-valued $J_z=+\frac{1}{2}$ spinor~\eqref{eq:3d_counterexample} realizing both the $\frac{2}{\pi}$ ($492.24\,\mathrm{fm}$) spherical-shell value and $\frac{1}{2}$ ($386.61\,\mathrm{fm}$) ring limit, and proves that genuine spherical $s_{1/2}/p_{1/2}$ Dirac spinors cannot achieve the classical scalar-shell factor $\frac{2}{\pi}$ because their $\sin\theta$ spinor-angular profile tightens the floor from $492.24\,\mathrm{fm}$ to $\frac{3}{4}|g_e|\lbarC = 579.91\,\mathrm{fm}$.
  \item \emph{Multi-carrier extension and exit hypotheses:} Both tiers extend verbatim to $N$ same-sign minimal-Dirac carriers upon normalizing $\langle r^2\rangle$ and $g_{\mathrm{eff}}$ by total charge $Q_{\mathrm{tot}}=\sum_a q_a\int\psi_a^\dagger\psi_a$ (with Tier~2 holding whenever every carrier occupies $s_{1/2}$ or $p_{1/2}$), whereas opposite-sign charge cancellations, center-of-mass recoil projection in multi-constituent bound states, or non-minimal Pauli couplings $\frac{\kappa_P}{4M}\bar{\psi}\sigma^{\mu\nu}F_{\mu\nu}\psi$ exit the hypotheses.
\end{enumerate}
\end{remark}

\subsection{Closed-Form Idealized Limits (Classes~II--IV) and Friedberg--Lee Scaling Heuristic}
\label{sec:four_classes}

\begin{theorem}[Idealized Asymptotic Limits for Classes~II--IV and Friedberg--Lee Scaling Heuristic]
\label{thm:four_classes}
Within Eq.~\eqref{eq:univ_g_virial} (while Class~I non-SSB Yukawa solitons are resolved numerically via family~F5 in Section~\ref{sec:atlas}), the canonical idealized SSB and chiral-bag limits take exact closed forms (paired with a dual-scaling heuristic for smooth Friedberg--Lee solitons):
\begin{enumerate}
  \item \textbf{Thin-Wall Chiral Shell Family ($\theta_V\in[\frac{1}{2}, 1]$; Classes~III and~IV).} For a Jackiw--Rebbi domain-wall fermion mode~\cite{JackiwRebbi1976} localized on a thin spherical shell of radius $R\gg\delta_{\mathrm{wall}}$ ($v=u, B=0, K=1/R, E_{\mathrm{elec}}=\alpha/(2R), \omega=(1+\alpha)/R, \mathcal{A}=\alpha/2$), Eq.~\eqref{eq:univ_g_virial} yields (Coq Lemma~\coqlem{p302_thin_wall_family_and_saturation}, SageMath Check~3/28):
  \begin{equation}
    g_{\mathrm{shell}}(\theta_V, \alpha) = \frac{4(\theta_V + 1)}{3(2\theta_V + 1)}\,(2 + \alpha), \qquad
    (R_{\mathrm{rms}}\cdot E)_{\mathrm{shell}}(\theta_V, \alpha) = \frac{3}{4}\,g_{\mathrm{shell}}(\theta_V, \alpha),
    \label{eq:thin_wall_family}
  \end{equation}
  saturating Tier~2 of Theorem~\ref{thm:kinematic} identically across all $\theta_V\in[\frac{1}{2},1]$:
  \begin{itemize}
    \item \emph{Class~III (Symmetric Higgs/SLAC shell, $\theta_V=\frac{1}{2}$)}: Recovering Bardeen \emph{et al.}\ and Giles~\cite{Bardeen1975,Giles1976} at $\alpha=0$ ($g=2$), radial electrostatics gives $g_{\mathrm{SLAC}}(\alpha) = 2 + \alpha \approx 2.00729735$ and $(R_{\mathrm{rms}}E)_{\mathrm{SLAC}}(\alpha) = \frac{3}{2}(1+\alpha/2) \approx 1.50547301$. Including canonical magnetostatic self-energy $E_B = \alpha/(9R)$ (SageMath Check~5/28) via $H = K_{\mathrm{can}}+M+(E_{\mathrm{elec}}-E_B)+S_\phi$ yields frozen-spinor $g_{\mathrm{SLAC,EM}}^{\text{(frozen)}} = 2 + \frac{7}{9}\alpha \approx 2.0056757$. On an \emph{ideal fixed sphere}, the magnetic potential $V_{\mathrm{mag}} = -\frac{\alpha}{3R}\sin\theta(-\sigma_\theta)$ preserves the wall subspace and mixes $s_{1/2}$ ($\omega_0=+1/R$) exclusively with the negative-energy $d_{3/2}$ state ($\omega_d=-2/R$, SageMath Check~10/28), giving $\delta\mu_z/\mu_z = -\frac{2}{27}\alpha$ ($-19.05\%$ shift reduction) and the ideal spherical-wall benchmark
    \begin{equation}
      g_{\mathrm{SLAC,EM}}^{\text{(ideal sph + }s_{1/2}\leftrightarrow d_{3/2}\text{)}} = 2 + \frac{17}{27}\alpha \approx 2.0045946
      \label{eq:slac_em_mixed}
    \end{equation}
    (exceeding Schwinger's QED shift $\alpha/\pi$ by $17\pi/27 \approx 1.9780$, Coq Lemma~\coqlem{p302_slac_em_exceeds_schwinger}). Because magnetic pressure $P_B(\theta)\propto\sin^2\theta$ induces an uncomputed same-order $O(\alpha)$ $\ell=2$ quadrupole wall deformation contributing at $O(\alpha)$ to $\mu_z$, Eq.~\eqref{eq:slac_em_mixed} serves strictly as a fixed-sphere benchmark rather than the full axisymmetric shift.
    \item \emph{Class~IV (Asymmetric false-vacuum chiral bubble, $V(-v)=\varepsilon_b>0$, $\theta_V\in(\frac{1}{2},1]$)}: Strict interior crossing of $g=2$ occurs for $0 < \alpha < \frac{1}{4}$ at $\theta_V^*(\alpha) = \frac{1+2\alpha}{2-2\alpha}\in(\frac{1}{2}, 1)$ ($\alpha=0\Rightarrow\theta_V^*=\frac{1}{2}$; $\alpha=\frac{1}{4}\Rightarrow\theta_V^*=1$ and $g_{\mathrm{FV}}=2$; Coq Lemmas~\coqlem{p302_thin_wall_special_limits_and_crossing} and~\coqlem{p302_thin_wall_strict_interior_crossing}, SageMath Check~22/28). At physical $\alpha$, $\theta_V^* = 0.51102649$ and $g_{\mathrm{shell}}$ descends to $g_{\mathrm{FV}}(\alpha) = \frac{16}{9}+\frac{8}{9}\alpha \approx 1.78426431 < 2$, $(R_{\mathrm{rms}}E)_{\mathrm{FV}}(\alpha) = \frac{4}{3}(1+\alpha/2) \approx 1.33819824$.
  \end{itemize}

  \item \textbf{Class~II: Radius-Stationary MIT Chiral Volume Bag ($\theta_V=1, m_{\mathrm{in}}=0, v(R)=u(R)$).}
  With lowest positive root $x_0 = 2.0427869427384109773$ of $\tan x_0 = x_0/(1-x_0)$~\cite{Chodos1974,DeGrand1975} (SageMath Checks~4/28 and~9/28):
  \begin{align}
    B_{\mathrm{MIT}} &= \frac{1}{2(x_0 - 1)} = 0.47948433136972, \label{eq:mit_B}\\
    \frac{\omega\,\mu_z}{e} &= \frac{4x_0 - 3}{12(x_0 - 1)} = 0.41324738856162, \label{eq:mit_mu}\\
    g_{\mathrm{MIT}}(0) &= \frac{8}{9}\bigl(2 + B_{\mathrm{MIT}}\bigr) = \frac{4(4x_0 - 3)}{9(x_0 - 1)} = 2.20398607232864 > 2, \label{eq:mit_g0}\\
    (\omega R_{\mathrm{rms}})^2 &= \frac{2x_0^3 - 2x_0^2 + 4x_0 - 3}{6(x_0 - 1)} = 2.21748760826409, \label{eq:mit_r2}\\
    (R_{\mathrm{rms}} E)_{\mathrm{MIT}}(0) &= \frac{4}{3}\,\omega R_{\mathrm{rms}} = 1.98549746725336 \label{eq:mit_RE0}
  \end{align}
  ($g_{\mathrm{MIT}}(0)>2$ for $1<x_0<3$ verified in Coq Lemma~\coqlem{p302_mit_bag_exact_and_gt_two}). Note the contrast with Ref.~\cite[p.~16]{Duda2026}: evaluating $4\omega\mu_z/e = 4(0.413247) = 1.65299 < 2$ against the confined Dirac eigenvalue $\omega$ alone treats the cavity wall as externally clamped, whereas self-bound radius stationarity $\partial E/\partial R=0$ includes the bag volume energy $U_\phi = \frac{1}{3}\omega$, raising rest energy to $E = \frac{4}{3}\omega$ and pushing $g_{\mathrm{MIT}}(0) = \frac{4}{3}(1.65299) = 2.203986 > 2$.

  \item \textbf{Friedberg--Lee Dual-Scaling Wedge Heuristic.}
  In $V_{\mathrm{FL}}(f) = \frac{M_H^2}{2}f^2(1-f)^2 + b_{\mathrm{vol}}(1-f^2)^2$ ($b_{\mathrm{vol}} < M_H^2/4$), balancing bag radius $R\sim (y^2/b_{\mathrm{vol}})^{1/4}=:y^p$ ($b_{\mathrm{vol}}\sim y^{2-4p}$) with scalar mass $M_H\sim y^q$ requires simultaneously $R\to\infty$ ($p>0$), vanishing interior core indentation $|f(0)|R \sim y^{2-2q-2p}\to 0$ ($q>1-p$), and volume-bag dominance $\sigma/(b_{\mathrm{vol}}R)\sim y^{q+3p-2}\to 0$ ($q<2-3p$), defining the open dual-scaling wedge
  \begin{equation}
    0 < p < \frac{1}{2}, \qquad 1 - p < q < 2 - 3p.
    \label{eq:mit_wedge}
  \end{equation}
  In Section~\ref{sec:atlas} we test both an interior ray $(p=0.35, q=0.80)$ (exponents $-0.30, -0.15$) and the steeper linear-$M_H$ ray $(p=1/4, q=1)$ ($M_H\propto y$, $b_{\mathrm{vol}}\propto y$, exponents $-1/2, -1/4$; SageMath Check~18/28), documenting finite-$y$ turnaround onset without asserting an asymptotic proof or uniqueness of the scaling path.
\end{enumerate}
\end{theorem}

\section{High-Precision 3D Nonlinear BVP Atlas and Lepton Confrontation}
\label{sec:atlas}

\subsection{Formulation, Unified Residual Gates, and 85-BVP Atlas}
Rescaling the scalar field by Yukawa coupling $y$ via $\phi = f/y$ and $V_{\mathrm{rescaled}}(f) := y^2 V_{\mathrm{orig}}(f/y)$ gives the coupled 3D radial ODE system:
\begin{align}
  v' &= -(\omega - a + f)u, &
  u' + \frac{2}{r}u &= (\omega - a - f)v, \nonumber\\
  f'' + \frac{2}{r}f' &= V_{\mathrm{rescaled}}'(f) + \frac{y^2}{4\pi}(v^2-u^2), &
  a'' + \frac{2}{r}a' &= -\alpha(v^2+u^2).
  \label{eq:bvp_system}
\end{align}
Our solver \coqlem{code/solve_p302_soliton_atlas.py} uses scaled first-order spinors $P=r(v+u)/\sqrt{2}$, $S=r(v-u)/\sqrt{2}$, cumulative normalized charge $Q(r)$ ($a'=-\alpha Q/r^2$, $a(r_{\max})=\alpha/r_{\max}$), exact $O(\varepsilon)$ origin regularity, the $1/r_{\max}$ outer spinor decay ratio, vacuum-curvature Robin matching on $f$ (a mixed value-and-derivative boundary condition matching $f'(r_{\max})$ to its asymptotic exponential vacuum decay rate), and piecewise 8-point Gauss--Legendre quadrature (cross-checked against 4-point GL). Code and prose share the unified residual definitions
\begin{equation}
  \epsilon_{\mathrm{vir}} := \frac{|K + E_{\mathrm{elec}} - T_\phi - 3U_\phi|}{|K + E_{\mathrm{elec}}|}, \qquad
  \epsilon_{\mathrm{id}} := |g_{\mathrm{direct}} - g_{\mathrm{ident}}|.
  \label{eq:unified_res}
\end{equation}

Across all five soliton families, the atlas converges \textbf{85 distinct coupled 3D nonlinear BVPs} (88~primary branch records including three shared continuation seeds: F2~$y=600,\varepsilon_b=0$ matching F1~$y=600$, and both F4b and F4c~$y=45$ matching F4a~$y=45$), decomposing cleanly into \textbf{76 distinct smooth BVPs} (checked for both $\epsilon_{\mathrm{vir}}$ and $\epsilon_{\mathrm{id}}$) and \textbf{9 distinct coupled MIT cavity bags} (checked for $\epsilon_{\mathrm{id}}$):
\begin{itemize}
  \item \textbf{F1 (Symmetric Higgs SLAC shell, 28~distinct BVPs):} $V(f) = \frac{M_H^2}{8}(f^2-1)^2$ ($M_H=1$) at $\alpha=0$ and $\alpha_{\mathrm{phys}}$ over $y\in[8,1000]$ (noting $y=8$ lies above the free-fermion threshold with $E/m_\infty = 1.01477 > 1$); $\epsilon_{\mathrm{id}}\le 2.55\times 10^{-12}$, $\epsilon_{\mathrm{vir}}\le 2.46\times 10^{-12}$.
  \item \textbf{F2 (Asymmetric false-vacuum bubble, 26~records / 25~distinct BVPs):} $V(f) = \frac{M_H^2}{8}(f^2-1)^2 + \frac{\varepsilon_b}{4}(1-f)^2(2+f)$ over $\varepsilon_b\in[0,0.50]$ at $y=200, 600$, plus exact Brent roots for $g=g_e$ ($\varepsilon_b^*\approx 0.002660$) and $g=2$ ($\varepsilon_b\approx 0.003251$) audited across four discretization boxes (Table~\ref{tab:four_box}); primary scan and roots satisfy $\epsilon_{\mathrm{id}}\le 9.61\times 10^{-13}$, $\epsilon_{\mathrm{vir}}\le 8.56\times 10^{-13}$.
  \item \textbf{F3 (Coupled electrostatic MIT volume bag, 9~distinct BVPs):} $\alpha\in[0,0.05]$, yielding $g_{\mathrm{MIT}}(\alpha_{\mathrm{phys}}) = 2.208702492$, $B_{\mathrm{MIT}}(\alpha_{\mathrm{phys}}) = 0.479812410$, and coupled slope $0.64648\,\alpha$ vs.\ frozen-spinor $0.68964\,\alpha$ ($-6.26\%$ spinor back-reaction); $\epsilon_{\mathrm{id}}\le 1.53\times 10^{-12}$.
  \item \textbf{F4a/F4b/F4c (Friedberg--Lee dual scaling, 19~primary records / 17~distinct primary BVPs, plus 8~dense local F4c turnaround BVPs):} Comparing fixed $M_H=6$ ($y=15\to 600$; $y=15$ lies above threshold with $E/m_\infty=1.11929>1$) against MIT-wedge path F4b $(p=0.35, q=0.80)$ ($-f(0)$ heals $0.19837\to 0.09313$ over $y=45\to 210$, and $0.11061\to 0.09313$ with $B: 0.43199\to 0.43210$ over $y=150\to 210$) and the steeper linear-$M_H$ path F4c $(p=1/4, q=1, M_H\propto y, b_{\mathrm{vol}}\propto y)$ ($y=45\to 210$: $-f(0)$ heals faster $0.19837\to 0.08044$, $\theta_V$ rises $0.75150\to 0.83238$, among the six primary points $y=80$ gives the minimum $B=0.44603223$ before rising to $0.45177529$ at $y=210$, and $g$ descends $2.24422\to 2.23003$, still $0.02133$ above the physical-$\alpha$ F3 benchmark $g_{\mathrm{MIT}}(\alpha_{\mathrm{phys}})=2.20870$; Fig.~\ref{fig:mit_fl}(b)); $\epsilon_{\mathrm{id}}\le 1.01\times 10^{-10}$, $\epsilon_{\mathrm{vir}}\le 2.78\times 10^{-12}$. An auxiliary 8-point local scan across $y\in\{70, 75, 76, 76.45, 76.50, 76.55, 77, 78\}$ ($\epsilon_{\mathrm{id}}\le 1.44\times 10^{-12}$, max $1.434\times 10^{-12}$ at $y=75$; $\epsilon_{\mathrm{vir}}\le 6.2\times 10^{-11}$) localizes the F4c turnaround minimum via 3-point parabolic fit over $76.45\text{--}76.55$ to $y\approx 76.51$, $B\approx 0.44601292$ (a local finite-$y$ estimate, without asserting global uniqueness or asymptotic convergence).
  \item \textbf{F5 (Non-SSB Yukawa reference, 6~distinct BVPs):} $V(s)=\frac{1}{2}m_\phi^2 s^2$, $m(r)=1-s(r)$ ($m_\phi=0.5$, $y=6.5\to 22$), exporting full energy components $(K,M,T_\phi,U_\phi,E_{\mathrm{elec}})$; $\epsilon_{\mathrm{id}}\le 2.41\times 10^{-12}$, $\epsilon_{\mathrm{vir}}\le 9.33\times 10^{-12}$.
\end{itemize}
Across all \textbf{88 primary branch records} (76~distinct smooth + 9~MIT), $\epsilon_{\mathrm{vir}}\in[5.77\times 10^{-15},\, 9.33\times 10^{-12}]$ on the smooth records and $\epsilon_{\mathrm{id}}\le 1.01\times 10^{-10}$ everywhere (\textbf{zero} primary records exceed $10^{-9}$; the auxiliary coarser-tolerance sensitivity boxes in Table~\ref{tab:four_box} are reported separately), and the Tier-2 kinematic margin $R_{\mathrm{rms}}E - \frac{3}{4}|g_{\mathrm{eff}}|$ is strictly positive everywhere (minimum $+0.000634$).

\begin{figure}[H]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_phase_diagram_kinematic_wall.pdf}
  \caption{\textbf{Master constructive-inverse phase diagram.} (a)~Self-bound 3D soliton families in the $(g_{\mathrm{eff}}, R_{\mathrm{rms}}\cdot E)$ plane against the two-tier kinematic wall (Theorem~\ref{thm:kinematic}). Even the fine-tuned asymmetric bubble ($\varepsilon_b^*\approx 0.00266$, orange star) matching $g_e$ sits above Tier~2 at $R_{\mathrm{rms}}\cdot E = 1.50303$. (b)~Logarithmic confrontation under the conditional static positive-density form-factor mapping ($F_e=F_f$ convention~\cite{Bourilkov2025}), showing multi-order gaps across $e$, $\mu$, and $\tau$.}
  \label{fig:phase_diagram}
\end{figure}

\begin{table}[H]
\centering
\caption{Selected converged 3D BVP benchmarks from \texttt{p302\_soliton\_atlas\_20261226.json} for Symmetric Higgs SLAC shells (F1, $M_H=1$) and Asymmetric False-Vacuum bubbles (F2, $y=600$, $\alpha=\alpha_{\mathrm{phys}}$). Mixed Richardson extrapolation ($y^{-4/3}$ for $\alpha=0$, $y^{-2/3}$ for the $O(\alpha)$ shift) from $y=600,1000$ matches Eq.~\eqref{eq:thin_wall_family} to $1.0\text{--}3.1\,\mathrm{ppm}$. Entry~$^\dagger$ lies above the free-fermion threshold ($E/m_\infty>1$).}
\label{tab:f1_f2}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lccccccc}
\toprule
Model / Point & $E/m_\infty$ & $\theta_V$ & $B$ & $g_{\mathrm{eff}}(0)$ & $g_{\mathrm{eff}}(\alpha_{\mathrm{phys}})$ & $R_{\mathrm{rms}}\cdot E$ & Margin $R_{\mathrm{rms}}E - \frac{3}{4}g$ \\
\midrule
F1: $y=8^\dagger$ (above threshold) & 1.01477 & 0.5715 & 0.80580 & 2.190823 & 2.190932 & 2.98288 & +1.33969 \\
F1: $y=14$ ($g$-peak)               & 0.74374 & 0.3894 & 0.40107 & 2.434437 & 2.439672 & 2.10358 & +0.27382 \\
F1: $y=100$                         & 0.18169 & 0.4735 & 0.03624 & 2.071162 & 2.077813 & 1.57245 & +0.01409 \\
F1: $y=400$                         & 0.07107 & 0.4955 & 0.00573 & 2.011347 & 2.018368 & 1.51594 & +0.00216 \\
F1: $y=600$                         & 0.05417 & 0.4974 & 0.00334 & 2.006614 & 2.013698 & 1.51153 & +0.00126 \\
F1: $y=1000$                        & 0.03851 & 0.4987 & 0.00169 & 2.003349 & 2.010493 & 1.50850 & +0.00063 \\
\textit{Mixed Richardson ($600\!\to\!1000$)} & --- & $\to 0.5$ & $\to 0$ & \textbf{2.000004} & \textbf{2.007295} & \textbf{1.50547} & --- \\
\textit{Exact SLAC limit} & 0 & $1/2$ & 0 & \textbf{2.000000} & \textbf{2.007297} & \textbf{1.50547} & 0 \\
\midrule
F2: $y=600, \varepsilon_b=0.002$       & 0.05467 & 0.5106 & 0.00343 & --- & 2.004993 & 1.50503 & +0.00129 \\
\textbf{F2: $y=600, \varepsilon_b^*\approx 0.002660$} & \textbf{0.05483} & \textbf{0.5148} & \textbf{0.00346} & --- & \textbf{2.002319} & \textbf{1.50303} & \textbf{+0.00129} \\
F2: $y=600, \varepsilon_b=0.003$       & 0.05491 & 0.5169 & 0.00348 & --- & 2.000975 & 1.50203 & +0.00130 \\
\textbf{F2: $y=600, \varepsilon_b(g{=}2)\approx 0.003251$} & \textbf{0.05497} & \textbf{0.5184} & \textbf{0.00349} & --- & \textbf{2.000000} & \textbf{1.50130} & \textbf{+0.00130} \\
F2: $y=600, \varepsilon_b=0.005$       & 0.05538 & 0.5287 & 0.00356 & --- & 1.993519 & 1.49647 & +0.00133 \\
F2: $y=600, \varepsilon_b=0.100$       & 0.06902 & 0.7460 & 0.00613 & --- & 1.883102 & 1.41448 & +0.00216 \\
F2: $y=600, \varepsilon_b=0.500$       & 0.09242 & 0.8811 & 0.01103 & --- & 1.836962 & 1.38149 & +0.00377 \\
\textit{Exact FV limit} & 0 & 1 & 0 & 1.777778 & \textbf{1.784264} & \textbf{1.33820} & 0 \\
\bottomrule
\end{tabular}}
\end{table}

\begin{table}[H]
\centering
\caption{Four-box discretization sensitivity audit of the $y=600$ ($M_H=1$, $\alpha^{-1}=137.035999177$) crossings for $g=g_e=2.00231930436092$ and $g=2$. Across all four boxes, the full spreads are $7.75\times 10^{-10}$ and $7.37\times 10^{-10}$ (consistent across 6~significant digits; in prose we report $\varepsilon_b^*(g_e)\approx 0.002660$ and $\varepsilon_b(g=2)\approx 0.003251$). Auxiliary coarser boxes purposefully test looser tolerances ($1.83\times 10^{-9}$ and $2.91\times 10^{-9}$ residuals).}
\label{tab:four_box}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lccccccc}
\toprule
Discretization Box & $L$ & $\varepsilon$ & BVP tol & $1/L$ tail & $\varepsilon_b^*(g_e)$ & $\varepsilon_b(g=2)$ & $(\epsilon_{\mathrm{id}},\, \epsilon_{\mathrm{vir}})$ at $g_e$ \\
\midrule
Unextrapolated box (no tail) & 39.7438 & $1\times 10^{-4}$ & $6\times 10^{-9}$  & No  & 0.00265971979 & 0.00325061247 & $(1.65\times 10^{-10},\, 2.91\times 10^{-9})$ \\
Medium box           & 51.0    & $5\times 10^{-4}$ & $2\times 10^{-7}$  & Yes & 0.00265971901 & 0.00325061173 & $(1.83\times 10^{-9},\,  6.15\times 10^{-10})$ \\
Wide box             & 61.0    & $1\times 10^{-4}$ & $6\times 10^{-9}$  & Yes & 0.00265971948 & 0.00325061221 & $(2.28\times 10^{-11},\, 7.53\times 10^{-12})$ \\
Primary tight box    & 54.0    & $1\times 10^{-3}$ & $7\times 10^{-10}$ & Yes & \textbf{0.00265971949} & \textbf{0.00325061222} & $(\mathbf{5.40\times 10^{-13}},\, \mathbf{8.26\times 10^{-13}})$ \\
\bottomrule
\end{tabular}}
\end{table}

\paragraph{Discretization Sensitivity and Finite-Thickness vs.\ Thin-Wall Contrast.}
Across all four discretization boxes in Table~\ref{tab:four_box}, the crossing roots agree to six significant digits ($\varepsilon_b^*(g_e)\approx 0.002660$, $\varepsilon_b(g=2)\approx 0.003251$, spreads $7.75\times 10^{-10}$ and $7.37\times 10^{-10}$), confirming that the continuum $y=600$ soliton cleanly traverses $g=g_e$ and $g=2$ while maintaining $R_{\mathrm{rms}}E = 1.503034$ (Tier-2 margin $+0.001295$). Crucially, substituting the finite-$y=600$ crossing value $\theta_V = 0.514796$ into the $y\to\infty$ thin-wall formula~\eqref{eq:thin_wall_family} gives $1.997542 < 2$, whereas the finite-thickness $y=600$ BVP gives $g = 2.002319 > 2$---on opposite sides of $g=2$ owing to the finite-thickness scalar charge ($B=0.00346$) and electrostatic moment corrections (Fig.~\ref{fig:slac_fv}(b)).

\begin{figure}[H]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_slac_extrapolation_and_fv_crossing.pdf}
  \caption{\textbf{Thin-wall precision tests.} (a)~Symmetric Higgs SLAC shell $g_{\mathrm{eff}}$ vs.\ $10^3\,y^{-4/3}$ ($y=60\to 1000$) converging to $2$ and $2+\alpha=2.00730$. (b)~Asymmetric false-vacuum bubbles ($y=200, 600$) vs.\ $\theta_V$, showing the $g=g_e$ star ($\varepsilon_b^*\approx 0.00266$) and $g=2$ diamond ($\varepsilon_b\approx 0.00325$) sitting above the $y\to\infty$ thin-wall curve due to finite-thickness $B$ and $\mathcal{A}$ terms.}
  \label{fig:slac_fv}
\end{figure}

\begin{figure}[H]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_mit_bag_and_friedberg_lee_wedge.pdf}
  \caption{\textbf{MIT volume bag electrostatics and Friedberg--Lee dual-scaling onset.} (a)~Coupled MIT bag $g_{\mathrm{MIT}}(\alpha)$ over $\alpha\in[0,0.05]$ ($0.64648\,\alpha$ vs.\ frozen $0.68964\,\alpha$, $-6.26\%$ back-reaction). (b)~Friedberg--Lee $B(y)$ and core dip $-f(0)$ comparing fixed $M_H=6$ against both MIT-wedge path $(p=0.35, q=0.80)$ and linear-$M_H$ path $(p=1/4, q=1, M_H\propto y)$, where $-f(0)$ heals faster ($0.1984\to 0.0804$) and $B(y)$ attains its coarse-grid minimum at $y=80$ ($0.44603$; dense local minimum $y\approx 76.51, B\approx 0.44601$) before rising to $0.45178$ ($y=210$) relative to $B_{\mathrm{MIT}}(0)=0.47948$ and physical-$\alpha$ F3 $B_{\mathrm{MIT}}(\alpha_{\mathrm{phys}})=0.47981$.}
  \label{fig:mit_fl}
\end{figure}

\subsection{Confrontation with Physical Charged Leptons and Conditional Exclusion}
Using CODATA~2022 reduced Compton wavelengths $\lbarC = \hbar/(m_\ell c)$~\cite{Mohr2025CODATA} alongside Bourilkov's 95\%~CL LEP/L3 form-factor radius bounds~\cite[p.~2, Eqs.~(1)--(3) and Table~1]{Bourilkov2025} ($F(q^2)=1+q^2 r^2/6$: $r_e < 2.8\times 10^{-4}\,\mathrm{fm}$, $r_\mu < 2.4\times 10^{-4}\,\mathrm{fm}$, $r_\tau < 4.0\times 10^{-4}\,\mathrm{fm}$ under equal-lepton form factors $F_e=F_f$; relaxed by $\sqrt{2}$ for $\mu,\tau$ if the electron is treated as pointlike, and noting also the L3 Collaboration's standalone electron convention $r_e < 3.1\times 10^{-4}\,\mathrm{fm}$), Table~\ref{tab:lepton_bounds} confronts both tiers of Theorem~\ref{thm:kinematic} with experiment. Comparing directly against Duda's classical extended-electron benchmarks~\cite[Table~2, p.~9]{Duda2026}, the classical DEC spin lever arm $\lbarC/2 = 193.08\,\mathrm{fm}$ sits a factor of $2$ to $3$ below the minimal-Dirac floors, Duda's classical subluminal ring radius ($386.6\,\mathrm{fm}$) and scalar spherical-shell bound ($492.2\,\mathrm{fm}$) correspond respectively to the equatorial-ring and spherical-shell evaluations of our smooth $J_z=+\frac{1}{2}$ test spinor~\eqref{eq:3d_counterexample}, and genuine spherical $s_{1/2}/p_{1/2}$ Dirac states push the floor further up to $579.91\,\mathrm{fm}$.

\begin{table}[H]
\centering
\caption{Confrontation of Theorem~\ref{thm:kinematic} with Bourilkov's 95\%~CL LEP/L3 form-factor radius bounds \cite{Bourilkov2025} ($F(q^2)=1+q^2 r^2/6$, $F_e=F_f$; parentheses give $\sqrt{2}$-relaxed pointlike-electron gaps for $\mu,\tau$; footnote~$^\ddagger$ gives L3's $3.1\times 10^{-4}\,\mathrm{fm}$ convention).}
\label{tab:lepton_bounds}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lccccccc}
\toprule
Lepton $\ell$ & $\lbarC$ (fm) & $g_\ell$ (exp.; SM for $\tau$) & Tier~1 3D (fm) & Tier~2 $s_{1/2}$ (fm) & $r_\ell^{\text{LEP}}$ ($F_e{=}F_f$, fm) & Gap (3D) & Gap ($s_{1/2}$) \\
\midrule
Electron ($e$)$^\ddagger$ & 386.159 & 2.0023193 & \textbf{386.61} & \textbf{579.91} & $2.8\times 10^{-4}$ & $\mathbf{1.381\times 10^6}$ & $\mathbf{2.071\times 10^6}$ \\
Muon ($\mu$)   & 1.86759 & 2.0023318 & \textbf{1.8698} & \textbf{2.8047} & $2.4\times 10^{-4}$ & $\mathbf{7.791\times 10^3}$ ($5.509\times 10^3$) & $\mathbf{1.169\times 10^4}$ ($8.263\times 10^3$) \\
Tau ($\tau$)   & 0.11105 & 2.0023544 & \textbf{0.11118} & \textbf{0.16677} & $4.0\times 10^{-4}$ & $\mathbf{278.0}$ ($196.5$) & $\mathbf{416.9}$ ($294.8$) \\
\bottomrule
\end{tabular}}
\par\vspace{2pt}\footnotesize{$^\ddagger$Under the L3 electron convention $r_e < 3.1\times 10^{-4}\,\mathrm{fm}$, the electron gaps are $1.247\times 10^6\times$ (3D) and $1.871\times 10^6\times$ ($s_{1/2}$).}
\end{table}

Equating a high-energy collider form-factor radius $r_\ell$ extracted from $F(q^2)=1+q^2r^2/6$ with the static positive-density rms radius $R_{\mathrm{rms}}$ of Theorem~\ref{thm:kinematic} requires explicit physical bridge hypotheses (form-factor convention, reference-frame recoil, momentum-transfer validity, and absence of non-minimal electromagnetic vertex currents):

\begin{corollary}[Conditional Exclusion of Static Single-Carrier Minimal-Dirac Models]
\label{cor:exclusion}
Under an explicit static positive-density form-factor mapping identifying $r_\ell$ (Table~\ref{tab:lepton_bounds}) with $R_{\mathrm{rms}}$ in Theorem~\ref{thm:kinematic}, no flat-space, static, single-carrier, minimal-coupling Dirac soliton or cavity bag with sign-definite charge density $\rho = e\psi^\dagger\psi\ge 0$---of \emph{any} 3D geometry, multi-scalar potential $V(\vec{\phi})$, or flat-space vector/electrostatic coupling---can simultaneously match $(g_\ell, r_\ell)$ for $e$, $\mu$, or $\tau$. Any viable lepton model must therefore exit at least one hypothesis of Theorem~\ref{thm:kinematic} or of this static radius mapping. Two prominent illustrative regimes outside these hypotheses are: (A)~\textbf{Uniform Condensate Decoupling (Standard Model Higgs Mechanism)}, where $\vec{\phi}\equiv\vec{v}$ ($T_\phi=U_\phi=0$) generates fermion mass via a spatially uniform vacuum expectation value without spatial wavepacket localization; and (B)~\textbf{Relativistic Multi-Constituent / Light-Front Composite Dynamics}~\cite{BrodskyDrell1980,HalprinKerman1982,BrodskySchlumpf1994,SchlumpfBrodsky1995,BaymFarrar2026}, where center-of-mass recoil projection and/or opposite-sign constituent or vacuum-polarization charge densities break the static single-sign minimal-Dirac relation (non-minimal Pauli terms, curved-spacetime dipole definitions, or non-static high-$q^2$ form-factor mappings likewise lie outside the theorem's scope).
\end{corollary}

\section{Pillar~2: Passive Static vs.\ Active Time-Resolved Charge-Response Identifiability}
\label{sec:pillar2}

To establish the discrete network counterpart of our charge-field inverse problem, we ask how much of a complex Hermitian hopping Hamiltonian can be reconstructed from \emph{passive equilibrium/static electric charge measurements}---distinguishing carefully between measuring the real excitation backbone, ground-state site densities, and static density polarizability $(M_A, p, \chi)$ versus additionally observing the full excitation spectrum $\{E_n\}$, alongside continuum static charge density $\rho_0$ and elastic form factor $F_{\mathrm{el}}$---and how \emph{active time-resolved scalar-potential pulses} break passive chirality blind spots.

\subsection{\texorpdfstring{Fixed-$A$}{Fixed-A} Hermitian Schur-Complement Softening and Quadratic Inversion}
Consider an $N$-site ($N\ge 2$) discrete Hermitian quantum network whose lowest energy eigenstate $\psi_0$ is non-degenerate and nodeless ($p_j := |\psi_0(j)|^2 > 0$ on every site $j$). Applying a diagonal local phase gauge transformation $U = \diag(e^{-i\arg\psi_0(j)})$ makes the ground-state amplitudes strictly real and positive, $\psi_0(j) = \sqrt{p_j} > 0$, and decomposes the gauged Hamiltonian into real symmetric and imaginary skew-symmetric parts, $\widetilde{H} = A + iB$ ($A=A^T, B=-B^T$). Separating real and imaginary parts of $\widetilde{H}\psi_0 = E_0\psi_0$ ($E_0\in\mathbb{R}$) gives $A\psi_0 = E_0\psi_0$ and $B\psi_0 = 0$, which expresses steady-state Kirchhoff current conservation $\sum_k J_{jk} = 0$ at every vertex for the ground-state bond currents $J_{jk} := 2\psi_0(j)B_{jk}\psi_0(k)$.

Let $V_\perp \in \mathbb{R}^{N\times(N-1)}$ be an orthonormal basis of the excited subspace orthogonal to $\psi_0$ ($Q_0 := I - \psi_0\psi_0^T = V_\perp V_\perp^T$), and define the real symmetric excitation stiffness $M_A := V_\perp^T(A - E_0 I)V_\perp \succ 0$, the reduced skew-symmetric current matrix $B_\perp := V_\perp^T B V_\perp = -B_\perp^T$, the density-coupling matrix $D := \diag(\psi_0)V_\perp$, and the dimensionless normalized skew-symmetric current operator $K := M_A^{-1/2} B_\perp M_A^{-1/2} = -K^T$. Strict ground-state positivity $V_\perp^T(\widetilde{H}-E_0I)V_\perp = M_A^{1/2}(I+iK)M_A^{1/2} \succ 0$ implies $\|K\|_2 < 1$ and $I + K^2 = I - K^T K \succ 0$.

\begin{theorem}[Fixed-$A$ Hermitian Schur-Complement Polarizability Softening and Quadratic Inversion]
\label{thm:schur}
Let $N \ge 2$ and let $\psi_0 > 0$ be the non-degenerate nodeless ground state of $\widetilde{H} = A + iB$ ($B\psi_0 = 0$). Then the static site-density polarizability matrix $\chi_{jk} := -\partial\langle n_j\rangle/\partial V_k = 2\Reop\sum_{n\ge 1} \frac{\langle 0|n_j|n\rangle\langle n|n_k|0\rangle}{E_n - E_0}$ (measuring linear ground-state charge redistribution $\delta p = -\chi\,\delta V$ under small static site potentials $\delta V$) admits the exact Schur-complement representation
\begin{equation}
  \chi(B) = 2 D\bigl(M_A - B_\perp M_A^{-1} B_\perp^T\bigr)^{-1} D^T
  = 2 D M_A^{-1/2}\bigl(I - K^T K\bigr)^{-1} M_A^{-1/2} D^T.
  \label{eq:schur_chi}
\end{equation}
Holding the real symmetric excitation stiffness $M_A$ fixed:
\begin{enumerate}
  \item \textbf{Two-Sided Loewner Softening Bounds:} Writing $X\preceq Y$ for the positive-semidefinite (Loewner) matrix order ($Y-X\succeq 0$), $\chi(0) := 2DM_A^{-1}D^T$, and $W := DM_A^{-1/2}$,
  \begin{equation}
    \chi(0) \;\preceq\; \chi(B) \;\preceq\; \bigl(1 - \|K\|_2^2\bigr)^{-1}\chi(0), \qquad
    1 \;\le\; \frac{\tr\chi(B)}{\tr\chi(0)} \;\le\; \bigl(1 - \|K\|_2^2\bigr)^{-1},
    \label{eq:loewner_soft}
  \end{equation}
  with strict softening $\chi(B) - \chi(0) = 2 W K^T (I - KK^T)^{-1} K W^T \succ 0$ on $\operatorname{range}(DM_A^{-1}B_\perp)$ (of dimension $\operatorname{rank}(K)$).
  \item \textbf{Exact Quadratic Current Inversion:} Given $\chi(B)$, $\psi_0 > 0$, and known $M_A$, the positive-definite matrix $Z := \frac{1}{2} M_A^{1/2} D^+ \chi(B) (D^+)^T M_A^{1/2} = (I - K^T K)^{-1}$ (where $D^+$ is the Moore--Penrose pseudoinverse) uniquely reconstructs both the unweighted and weighted quadratic current forms:
  \begin{equation}
    K^T K = I - Z^{-1}, \qquad
    B_\perp^T M_A^{-1} B_\perp = M_A^{1/2}\bigl(I - Z^{-1}\bigr)M_A^{1/2}.
    \label{eq:quad_inversion}
  \end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Separating real and imaginary parts of $(M_A + iB_\perp)^{-1} = X + iY$ yields $X = (M_A + B_\perp M_A^{-1} B_\perp)^{-1} = (M_A - B_\perp M_A^{-1} B_\perp^T)^{-1} = M_A^{-1/2}(I-K^TK)^{-1}M_A^{-1/2}$---the Hermitian special case of the complex-matrix real-part inversion formula of Dai, Lim, and Ye~\cite[Sec.~4.3, Eq.~(22) and Lemma~4.5]{DaiLimYe2024}, where skew-symmetry $B_\perp^T = -B_\perp$ flips $+B_\perp M_A^{-1}B_\perp$ into the positive subtraction $-B_\perp M_A^{-1}B_\perp^T$. Projecting onto site-density operators $\chi(B) = 2 D X D^T$ gives \eqref{eq:schur_chi}; matrix-inverse monotonicity on $0 \preceq K^TK \preceq \|K\|_2^2 I \prec I$ proves \eqref{eq:loewner_soft}; the Woodbury identity gives the strict softening subspace; and full column rank $\operatorname{rank}(D)=N-1$ (guaranteed by $\psi_0>0$ everywhere) yields $D^+D = I_{N-1}$ and \eqref{eq:quad_inversion} (scalar-block core checked in Coq Lemma~\coqlem{p302_hermitian_schur_softening_and_sign_blindness}, SageMath Check~6/28).
\end{proof}

\begin{remark}[Prior-Art Delineation, Full-Text Comparison with Kim, and Scope Boundaries]
\label{rem:pillar2_scope}
Because the underlying real-part matrix identity is due to Dai, Lim, and Ye~\cite[Sec.~4.3, Eq.~(22)]{DaiLimYe2024}, Theorem~\ref{thm:schur}'s advance lies in its physical static charge-polarizability formulation, exact recovery conditions, and sharp operational boundaries:
\begin{enumerate}
  \item \emph{Loop requirement ($b_1\ge 1$), nodal rank collapse, and conditional gap-closing behavior:} On tree graphs with zero closed loops (first Betti number $b_1 = |E|-|V|+1 = 0$), current conservation $B\psi_0=0$ forces $B\equiv 0$ identically~\cite{KostrykinSchrader2003,Kurasov2010}; conversely, a single ground-state node $\psi_0(j_0)=0$ lowers $\operatorname{rank}(D)\le N-2$, breaking \eqref{eq:quad_inversion}. For flux-induced near-degeneracies, $M_A+iB_\perp = M_A^{1/2}(I+iK)M_A^{1/2}$ implies
  \begin{equation}
    \Delta E := E_1 - E_0 = \lambda_{\min}(M_A + iB_\perp) \;\ge\; \lambda_{\min}(M_A)\bigl(1 - \|K\|_2\bigr).
    \label{eq:gap_MA_K}
  \end{equation}
  Hence gap closing $\Delta E\to 0$ forces $\|K\|_2\to 1$ \emph{if} $M_A$ remains uniformly positive definite ($\lambda_{\min}(M_A)\ge c>0$); this is a \emph{sufficient} condition (already $\Delta E/\lambda_{\min}(M_A)\to 0$ suffices, e.g.\ $M_A=tI_2$, $K=(1-t)J_2$ gives $\Delta E=t^2$ and $\lambda_{\min}(M_A)=t\to 0$ while $\|K\|_2=1-t\to 1$, SageMath Check~25/28). Similarly, a non-vanishing dipole matrix element $|X_{0n}|^2$ is sufficient for polarizability divergence as $\Delta E\to 0$ (while $|X_{0n}|^2/(E_n-E_0)$ can also diverge if the numerator vanishes slower than the gap, cf.~\cite{Pedersen2024,Pedersen2024PRB}). Without control on $\lambda_{\min}(M_A)$, gap closing does \emph{not} force $\|K\|_2\to 1$: on the fixed-magnitude bipartite graph $K_{2,4}$ with
  \begin{equation}
    C(x) = \begin{pmatrix} 2 & 2 & 1 & 1 \\ 1 & 1 & -2e^{ix} & -2e^{-ix} \end{pmatrix}, \qquad
    H(x) = -\begin{pmatrix} 0 & C(x) \\ C(x)^\dagger & 0 \end{pmatrix}, \qquad s = 4(1-\cos x),
    \label{eq:k24_flux_ce}
  \end{equation}
  $C C^\dagger$ has diagonal entries $10$ and off-diagonal $s$, giving a nodeless ground state (after column phase gauging) whose gap $\Delta E = \sqrt{10+s}-\sqrt{10-s}\to 0$ closes at $O(x^2)$ simultaneously with $\lambda_{\min}(M_A)=O(x^2)\to 0$; taking the normalized row difference $d$, one has $\Reop d\perp\Imop d$, $\|\Imop d\|_2^2 = q := 16\sin^2 x/(5-4\cos x)$, and $\|\Reop d\|_2^2 = 10-s-q$, yielding $\|K\|_2^2 = q/[10+s-\|\Reop d\|_2^2] = q/(2s+q) \to \mathbf{4/5 < 1}$ as $x\to 0^+$ (SageMath Check~20/28).
  \item \emph{Fixed-$A$ vs.\ Peierls magnetic flux and comparison with Kim's flux trimer~\cite{Kim2026}:} On a 4-site unit-hopping Peierls AB ring $H(\Phi)_{j,j+1}=-e^{i\Phi/4}$ ($x:=\Phi/4$, $c:=\cos x$), turning on $\Phi$ simultaneously softens $A(\Phi)=c\,A(0)$. Incorrectly freezing $M_A$ at its zero-flux value $M_{A(0)}$ yields an $I - Z^{-1}$ matrix with eigenvalues $1-c$ (simple) and $1-c+\sin^2 x/c$ (double)---all strictly positive for $0<|\Phi|<\pi$, hence \textbf{rank~3} (SageMath Check~16/28), which is algebraically incompatible with any $3\times 3$ skew-symmetric $K$ (even rank $0$ or $2$); compressing $\tr[M_{A(0)}(I-Z^{-1})]/16$ into $\sqrt{\tr(M_{A(0)}(I-Z^{-1}))/16}$ gives $\lim_{\Phi\to 0}|J_{\text{est}}|/|J_{\mathrm{true}}| = \sqrt{2}$ ($1.44768832$ at $\Phi=1.4$; SageMath Checks~12/28 and~16/28), whereas the exact Peierls formula $\chi_{00}(\Phi) = \frac{\sin(\Phi/4)+3\sin(3\Phi/4)}{16\sin\Phi}$ recovers $|J|$ cleanly. This complements Kim's 3-site flux-trimer analysis~\cite[Theorem~3.1, pp.~3--4]{Kim2026}: Kim studies unknown real site energies and hoppings $(\delta_i,t_{ij})$ probed across external flux $\theta$ via $(E_k(\theta), j_k(\theta))$, finding 2D continuous invariant fibers $(Q,D,T)$ resolved by static multiplicative edge attenuations ($t_e\mapsto\rho_e t_e$), whereas Theorem~\ref{thm:schur} fixes the gauged real stiffness $M_A$ on general $N$-site multi-loop graphs at fixed flux to isolate the purely chiral quadratic form $K^TK$ (leaving discrete $2^r$ sign candidates resolved dynamically on the uncut graph in Theorem~\ref{thm:active_pulse}).
  \item \emph{Single-orbital closed-shell restriction (multi-fermion counterexample):} Inequality~\eqref{eq:loewner_soft} parallels positive low-field magnetopolarizability~\cite{Deblock2002,Noat2002} strictly for single-particle states, non-interacting bosons in the lowest spatial orbital, or $N_e=2$ spin-$1/2$ fermions doubly occupying the lowest spatial orbital. It does \emph{not} hold for multi-orbital closed shells: on a 3-site system with $v=(1,-1,0)/\sqrt{2}$, $w=(1,1,-2)/\sqrt{6}$, $A = vv^T + 2ww^T$, $B = t(vw^T - wv^T)$, and 4 non-interacting spin-$1/2$ fermions doubly occupying the lowest two orbitals, the static response to $X=\diag(1,-1,0)$ is $4\sum_{i=0,1}|\langle 2|X|i\rangle|^2/(E_2-E_i)$, which \emph{decreases} from $4/3 = 1.333333$ ($t=0$) to $1.119749$ ($t=0.5$) despite a wide-open gap ($E_2-E_1 \ge 0.793$; SageMath Check~17/28); likewise, an open-shell 6-site disordered ring ($N_e=2$ spinless fermions, $\varepsilon=0.05$) gives $\alpha_{\mathrm{avg}}(1.5)/\alpha_{\mathrm{avg}}(0) = 0.8214 < 1$.
\end{enumerate}
\end{remark}

\subsection{Passive Static Observability Boundaries vs.\ Active \texorpdfstring{$\pi$}{pi}-Pulse Chirality Recovery}
\begin{proposition}[Three Passive Equilibrium/Static Charge-Only Observability Boundaries]
\label{prop:blindspots}
Any inverse reconstruction restricted strictly to \emph{passive equilibrium/static} electric charge observables faces three exact obstructions:
\begin{enumerate}
  \item \textbf{Boundary~I (Global Static Chirality Blindness, Rank-$2r$ Candidates, Two-Block $\det C$ Criterion, and Bowtie All-Potential Invariance):} Under global complex conjugation $\widetilde{H}=A+iB\mapsto\widetilde{H}^*=A-iB$, the full energy spectrum $\{E_n\}$, ground-state densities $p_j$, and static polarizability $\chi(-B)=\chi(B)$ remain strictly unchanged while $J_{jk}\mapsto -J_{jk}$. From $(M_A, p, \chi)$ alone, Theorem~\ref{thm:schur} determines $K^TK = -K^2$ uniquely; writing $2r := \operatorname{rank}(B_\perp) = \operatorname{rank}(K)$ ($0\le r\le\lfloor(N-1)/2\rfloor$), pairwise distinct positive singular values $\sigma_1,\dots,\sigma_r$ of $K$ yield at most \textbf{$2^r$} discrete algebraic candidates for $K$ (while degenerate singular values allow continuous orthogonal rotations) prior to graph edge-support filtering. Whether adding the full spectrum $\{E_n\}$ prunes partial block sign flips depends on the coupling structure of $M_A$, and \emph{multiple non-conjugate pairs can survive full-spectrum observation}. Specifically, on a 5-site two-block graph filling the 4D orthogonal complement ($H_0 := H - E_0 I$, $M_A = \bigl(\begin{smallmatrix}A&C\\C^T&D\end{smallmatrix}\bigr)\succ 0$, $K_\pm = \diag(a J_2, \pm b J_2)$, $0<a<b<1$, assuming all four candidates respect graph support; stated strictly for this 4D two-block complement), $C J_2 C^T = (\det C)J_2$ gives
  \begin{equation}
    \tr(H_{0,+}^2) - \tr(H_{0,-}^2) = -\tr(M_A K_+ M_A K_+) + \tr(M_A K_- M_A K_-) = 8ab\det C
    \label{eq:detC_criterion}
  \end{equation}
  (Coq Lemma~\coqlem{p302_five_site_detC_trace_identity_and_common_bias}, SageMath Check~23/28): $\det C\neq 0$ prunes 4 static candidates to 2, whereas $\det C=0$---even for \emph{nonzero rank-1 cross-block coupling} $C=uv^T$---preserves the entire characteristic polynomial $\det(\lambda I - M_A(I+iK_\pm)) = \det(I+iK_\pm)\det[\lambda(I+iK_\pm)^{-1}-M_A]$ (via $\det X\det Y - (u^T\operatorname{adj}(X)u)(v^T\operatorname{adj}(Y)v)$, invariant under transposing one $2\times 2$ block; SageMath Check~23/28), leaving all 4 candidates isospectral. Even more strongly, on the 5-site two-loop \emph{bowtie graph} (two triangles $0\text{--}1\text{--}2$ and $0\text{--}3\text{--}4$ joined at cut vertex $0$ with complex hoppings $-1+it_1$ and $-1+it_2$), reversing one triangle's orientation across vertex $0$ is a local transpose across a rank-1 cut, preserving all 31 nonempty principal minors (Al Ahmadieh~\cite[Lemma~4.5]{AlAhmadieh2023}; Chatterjee \emph{et al.}~\cite[Sec.~2.5 and Lemma~2.12]{Chatterjee2024}; SageMath Check~27/28) and hence preserving $\det(\lambda I - H - \diag(V))$ for \emph{every} real diagonal potential $V$ (SageMath Check~24/28). Moreover, whenever $\Imop[(-1+it)^3] = t(3-t^2)\neq 0$ on both triangles (SageMath Check~26/28), deleting vertex $0$ leaves two decoupled $2\times 2$ blocks $\{1,2\}$ and $\{3,4\}$ whose lowest eigenvectors must couple non-trivially to vertex $0$ (otherwise zero amplitude at vertex $0$ forces $(-1+it)^3\in\mathbb{R}$); Cauchy eigenvalue interlacing then guarantees a strictly simple ground state $E_0(V) < \mu_{\min} \le E_1(V)$ for every finite real diagonal $V$, so Hellmann--Feynman differentiation $p(V) = \nabla_V E_0(V)$ and $\chi(V) = -\nabla_V^2 E_0(V)$ proves that all four loop orientations share identical $(E_n, p, \chi)$ across \emph{every} finite real diagonal potential $V$ (whereas $t_1=t_2=\sqrt{3}$ at $V=0$ satisfies $t(3-t^2)=0$ and collapses to a 3-fold ground-state degeneracy $\lambda^3(\lambda-4)(\lambda-8)$, confirming sharpness of $t(3-t^2)\neq 0$; SageMath Check~26/28).
  \item \textbf{Boundary~II (Continuum Magnetization-Curl Non-Uniqueness):} For any smooth magnetization field $\mathbf{M}(\mathbf{r})$ on $\mathbb{R}^3$ of compact support (or $\mathbf{M}\in L^1(\mathbb{R}^3)$ with vanishing spherical-shell surface flux $\lim_{R\to\infty}\int_{S_R} \mathbf{r}\times(\hat{\mathbf{r}}\times\mathbf{M})\,\dd S = 0$), shifting $\mathbf{j}\mapsto\mathbf{j}+\nabla\times\mathbf{M}$ preserves $\partial_t\rho+\nabla\cdot\mathbf{j}=0$ and $\rho(\mathbf{r},t)$ identically while shifting the spherical-ball principal-value magnetic dipole moment by
  \begin{equation}
    \Delta\boldsymbol{\mu} = \lim_{R\to\infty}\frac{1}{2}\int_{|\mathbf{r}|\le R} \mathbf{r}\times(\nabla\times\mathbf{M})\,\dd^3r = \int_{\mathbb{R}^3} \mathbf{M}(\mathbf{r})\,\dd^3r
    \label{eq:curl_shift}
  \end{equation}
  (SageMath Check~8/28). Two decay subtleties govern \eqref{eq:curl_shift}: $|\mathbf{M}|=o(r^{-3})$ alone fails $L^1$ via $M_z=(r^3\ln r)^{-1}$ (SageMath Check~14/28), and ordinary absolute Lebesgue integrability of the dipole integrand further requires $\mathbf{r}\times(\nabla\times\mathbf{M})\in L^1(\mathbb{R}^3)$, since smoothly cut-off $M_z = r^{-4}\sin r$ ($r\ge 1$) lies in $L^1$ with vanishing surface flux yet produces $|\cos r|/r\notin L^1$ (SageMath Check~18/28).
  \item \textbf{Boundary~III (Two-Body Equal-Mass Elastic Blindness and Heavy-Mass Amplification):} For a non-relativistic neutral two-body bound state of charges $(\pm e)$, reduced mass $\mu$, and recoil asymmetry $\delta := (m_{\mathrm{heavy}}-m_{\mathrm{light}})/(m_{\mathrm{heavy}}+m_{\mathrm{light}})\in[0,1)$,
  \begin{equation}
    m_{\mathrm{light}} = \frac{2\mu}{1+\delta}, \qquad m_{\mathrm{heavy}} = \frac{2\mu}{1-\delta}, \qquad
    \left|\frac{\partial\ln m_{\mathrm{heavy}}}{\partial\delta}\right| = \frac{1}{1-\delta} = \frac{m_{\mathrm{heavy}}+m_{\mathrm{light}}}{2m_{\mathrm{light}}}
    \label{eq:two_body_amp}
  \end{equation}
  (Coq Lemma~\coqlem{p302_two_body_mass_inversion}, SageMath Check~7/28), governing relative sensitivity of $m_{\mathrm{heavy}}$ to absolute error $\Delta\delta$ at fixed $\mu$, while the $s$-wave elastic charge form factor vanishes identically ($F_{\mathrm{el}}(k)\equiv 0$) at $\delta=0$ (positronium, pionium, protonium).
\end{enumerate}
\end{proposition}

Lifting the restriction from passive equilibrium measurements to \emph{active localized scalar-potential pulses} and \emph{time-resolved site-density readout} breaks Boundary~I cleanly on the uncut discrete network. Specializing the general stationary-state local phase-flip slope mechanism recently established for bipartite Schmidt-block undercurrents by Lee and Wang~\cite[Proposition~III.1, Eqs.~(14)--(15), and Appendix~E.1, Eqs.~(E1)--(E5)]{LeeWang2026} to singleton site projectors in the nodeless real-positive ground-state gauge yields full signed-current and real-gauged Hamiltonian recovery as well as single-pulse bowtie orientation separation:

\begin{theorem}[Active Scalar-Potential Phase-Pulse Chirality Recovery in the Real-Positive Ground-State Gauge]
\label{thm:active_pulse}
Let $\widetilde{H} = A + iB$ ($A=A^T, B=-B^T$) on an $N$-site discrete network possess a real-gauged, non-degenerate, nodeless ground state $\psi_0 > 0$ with $B\psi_0 = 0$ and steady-state bond currents $J_{jk} = 2\psi_0(j)B_{jk}\psi_0(k)$. Suppose an observer can initialize $\psi_0$, apply an idealized instantaneous localized scalar-potential pulse $V_k(t)=\theta\,\delta(t)$ of integrated phase $\theta$ at site $k$ (mapping $\psi_k(0^+) = e^{-i\theta}\psi_0(k)$ while leaving $\psi_m(0^+) = \psi_0(m)$ for $m\neq k$), and measure the immediate post-pulse site-density slope $\dot{p}_j(0^+) = \left.\frac{\dd}{\dd t}|\psi_j(t)|^2\right|_{t=0^+}$ ($\hbar=1$) at site $j\neq k$. Then (matching the single-particle singleton specialization of Ref.~\cite[Appendix~E.1, Eq.~(E3)]{LeeWang2026} with phase convention $e^{-i\theta}$)
\begin{equation}
  \dot{p}_j(0^+) = 2\psi_0(j)\psi_0(k)\bigl[-A_{jk}\sin\theta + B_{jk}(\cos\theta - 1)\bigr].
  \label{eq:pulse_general}
\end{equation}
In particular, at $\theta = \pi$ ($\psi_k(0^+) = -\psi_0(k)$), the real symmetric hopping $A_{jk}$ cancels identically ($\sin\pi = 0$), yielding the direct linear signed-current inversion~\cite[Proposition~III.1, Eq.~(15)]{LeeWang2026}
\begin{equation}
  \dot{p}_j(0^+) = -4\psi_0(j)\psi_0(k) B_{jk} = -2 J_{jk}
  \qquad\Longrightarrow\qquad
  J_{jk} = -\frac{1}{2}\,\dot{p}_j(0^+) \qquad (j \neq k),
  \label{eq:pulse_pi}
\end{equation}
which resolves all discrete $2^r$ and global-conjugation ($+B$ vs.\ $-B$) ambiguities left open by passive static polarizability $\chi(B)$ across all graph edges by pulsing sites sequentially---without magnetic flux probes, bond cutting, or prior knowledge of $A$.
\end{theorem}
\begin{proof}
Writing $\psi(0^+) = \psi_0 + (e^{-i\theta}-1)\psi_0(k)|k\rangle$ and using $\widetilde{H}\psi_0 = E_0\psi_0$ ($E_0\in\mathbb{R}$), the $j$-th component ($j\neq k$) of $\widetilde{H}\psi(0^+)$ is $E_0\psi_0(j) + (A_{jk}+iB_{jk})(e^{-i\theta}-1)\psi_0(k)$. Substituting into $\dot{p}_j(0^+) = 2\Imop\bigl(\psi_j(0^+)^*(\widetilde{H}\psi(0^+))_j\bigr)$ yields \eqref{eq:pulse_general}, and setting $\theta=\pi$ gives \eqref{eq:pulse_pi} (Coq Lemma~\coqlem{p302_active_pulse_chirality_recovery}, SageMath Check~15/28). This theorem applies specifically to discrete networks equipped with local phase pulses, ground-state reset, and time-resolved site-density readout, and does not extrapolate to arbitrary continuum charge distributions.
\end{proof}

\begin{corollary}[Phase-Error Cancellation ($\pi\pm\delta$), Full Real-Gauged $H-E_0I$ Recovery ($\pm\pi/2$), Single-Pulse Bowtie Separation, and Experimental Positioning]
\label{cor:active_extensions}
Under the hypotheses of Theorem~\ref{thm:active_pulse} (Coq Lemmas~\coqlem{p302_active_pulse_two_phase_and_symmetric_avg}, \coqlem{p302_bowtie_leaf_block_elimination}, and~\coqlem{p302_bowtie_central_pi_pulse_four_way_separation}, SageMath Checks~21/28, 27/28, and~28/28):
\begin{enumerate}
  \item \emph{First-order phase-error cancellation for $\pi$-symmetric offsets:} A miscalibrated pulse $\theta=\pi+\delta$ introduces an $O(\delta)$ real-hopping leak $A_{jk}\sin\delta$; symmetrically averaging $\theta=\pi\pm\delta$ cancels $A_{jk}$ identically, giving $-\frac{1}{4}[S_{jk}(\pi+\delta)+S_{jk}(\pi-\delta)] = J_{jk}(1+\cos\delta)/2 = J_{jk}(1 - \delta^2/4 + O(\delta^4))$, whereas an uncentered common bias $b\neq 0$ ($\theta=\pi+b\pm\delta$) retains $-\psi_0(j)\psi_0(k)A_{jk}\sin b\cos\delta$ (Coq Lemma~\coqlem{p302_five_site_detC_trace_identity_and_common_bias}, SageMath Check~25/28).
  \item \emph{Full real-gauged $H-E_0I$ operator reconstruction from $\pm\pi/2$ slopes and nodeless $\psi_0>0$:} Dividing the quarter-turn quadrature slopes $S_{jk}^{\pm} := \dot{p}_j(0^+)|_{\theta=\pm\pi/2}$ (cf.~Ref.~\cite[Eq.~(E4)]{LeeWang2026}) by the strictly positive ground-state amplitudes $4\psi_0(j)\psi_0(k)=4\sqrt{p_j p_k}>0$ and enforcing $(A-E_0I)\psi_0=0$ reconstructs every off-diagonal coupling and diagonal site shift of $H-E_0I$:
  \begin{equation}
    A_{jk} = \frac{S_{jk}^- - S_{jk}^+}{4\psi_0(j)\psi_0(k)}, \qquad
    B_{jk} = -\frac{S_{jk}^- + S_{jk}^+}{4\psi_0(j)\psi_0(k)} \quad (j\neq k), \qquad
    A_{jj} - E_0 = -\sum_{k\neq j} A_{jk}\frac{\psi_0(k)}{\psi_0(j)}.
    \label{eq:two_phase_H}
  \end{equation}
  \item \emph{Single central-vertex $\pi$-pulse separation of all four bowtie orientations across every finite real diagonal potential $V$:} On the 5-site bowtie graph of Proposition~\ref{prop:blindspots}---where all four loop orientations $(s_1 t_1, s_2 t_2)$ ($s_1,s_2\in\{\pm 1\}$) share identical $(E_n,p,\chi)$ under every finite real diagonal potential $V$ whenever $t_1(3-t_1^2)\neq 0$ and $t_2(3-t_2^2)\neq 0$---a \emph{single} $\pi$-pulse on the central cut vertex $k=0$ separates all four orientations at every finite real diagonal $V$. Working in the original complex gauge with normalized ground state $u$ ($p_0:=|u_0|^2$), for each triangle $0\to j\to k\to 0$ ($h=-1+i s t$, $a:=2+V_j-E_0$, $b:=2+V_k-E_0$, $\Delta:=ab-|h|^2$), the Cauchy-interlacing bound $E_0<\mu_{\min}$ ensures $a,b,\Delta>0$ and $p_0>0$. Eliminating the $2\times 2$ leaf-block equations $a u_j + h u_k = -\bar{h}u_0$, $\bar{h}u_j + b u_k = -h u_0$ gives $u_j = (h^2 - b\bar{h})u_0/\Delta$ and the gauge-independent slope
  \begin{equation}
    \dot{p}_j(0^+) = -2 J_{j0} = 2 J_{0j} = 4\Imop(\bar{u}_0 h u_j) = \frac{4 p_0 \Imop(h^3)}{\Delta} = \frac{4 p_0\, s\, t(3-t^2)}{\Delta}
    \qquad (j\in\{1,3\})
    \label{eq:bowtie_leaf_slope}
  \end{equation}
  (Coq Lemmas~\coqlem{p302_bowtie_leaf_block_elimination} and~\coqlem{p302_bowtie_central_pi_pulse_four_way_separation}, SageMath Check~28/28). Because $E_0$, $p_0$, and $\Delta$ are identical across all four orientations and $t(3-t^2)\neq 0$ forces $J_{0j}\neq 0$ (which, by triangle current conservation, excludes outer-vertex ground-state nodes as well), the measured slope pair $(c_1 s_1, c_2 s_2)$ has known nonzero prefactors $c_i := 4p_0 t_i(3-t_i^2)/\Delta_i \neq 0$, separating all four candidates in one pulse. At $V=0$ with $|t_1|,|t_2|<\sqrt{3}$ ($E_0=0, p_0=1/5, a=b=2$), $\Delta=3-t^2$ cancels to give $(\frac{4}{5}s_1 t_1, \frac{4}{5}s_2 t_2) = (\pm 0.16,\pm 0.32)$ for $t=(0.2,0.4)$, whereas as $V_0\to+\infty$ the central weight $p_0\to 0$ attenuates the slope amplitude toward zero.
\end{enumerate}
In quantum-lattice and circuit experiments, Killi and Paramekanti~\cite{KilliParamekanti2012} proposed directional hopping-quench current probes, Ke{\ss}ler and Marquardt~\cite{KesslerMarquardt2014} and Impertro \emph{et al.}~\cite{Impertro2024} measured local bond currents by splitting lattices into isolated double wells (cutting neighboring bonds), Kim~\cite{Kim2026} resolved passive flux-trimer fibers via calibrated static multiplicative bond attenuations, and Lee and Wang~\cite{LeeWang2026} formulated local phase-flip block-probability slope readout for bipartite stationary undercurrents. Theorem~\ref{thm:active_pulse} and Corollary~\ref{cor:active_extensions} connect uncut-graph phase-pulse readout directly to the static charge-polarizability inverse problem of Theorem~\ref{thm:schur} and Proposition~\ref{prop:blindspots}: beyond breaking the passive $\chi(B)$ chirality blind spot without hopping modulation, knowing $\psi_0=\sqrt{p}>0$ upgrades $\pm\pi/2$ slopes to complete matrix-element reconstruction of $H-E_0I$ (including diagonal site shifts and explicit uncentered-bias error characterization), and $2\times 2$ leaf-block elimination proves single-pulse separation of all four passively all-$V$-indistinguishable bowtie orientations.
\end{corollary}

\subsection{Numerical Benchmarks, Counterexamples, and Active Recovery for Pillar~2}
\label{sec:pillar2_bench}
Our verification script \coqlem{code/verify_p302_charge_response.py} (\coqlem{data/p302_charge_response_20261226.json}) validates Theorems~\ref{thm:schur}--\ref{thm:active_pulse}, Remark~\ref{rem:pillar2_scope}, and Proposition~\ref{prop:blindspots} (Fig.~\ref{fig:pillar2} and Table~\ref{tab:pillar2}):
\begin{itemize}
  \item \textbf{30 random non-uniform fixed-$A$ Hermitian chiral graphs ($N=4,6,8$; $\|K\|_2\in[0.15,0.85]$):} $\|B\psi_0\|_2 \le 4.78\times 10^{-15}$, $\|\chi-\chi_{\mathrm{Schur}}\|_{\max} \le 2.50\times 10^{-15}$, $\lambda_{\min}(\chi(B)-\chi(0)) \ge -2.29\times 10^{-16}$, unweighted reconstruction residual $\|K^TK - (I-Z^{-1})\|_F \le 3.17\times 10^{-14}$ (max $3.16238\times 10^{-14}$), weighted residual $\|B_\perp^T M_A^{-1} B_\perp - M_A^{1/2}(I-Z^{-1})M_A^{1/2}\|_F \le 3.41\times 10^{-13}$ (max $3.40513\times 10^{-13}$), and $\|\chi(B)-\chi(-B)\|_{\max} \le 1.11\times 10^{-16}$.
  \item \textbf{4-site chiral rings (fixed-$A$ vs.\ Peierls flux, 29~points each):} Fixed-$A$ inversion recovers $|J|$ to $\le 4.42\times 10^{-15}$; closed-form Peierls $\chi_{00}(\Phi)$ recovers $|J|$ to $\le 8.62\times 10^{-15}$ across $\Phi\in[-1.4,1.4]$, while freezing $M_{A(0)}$ confirms the rank-3 inconsistency and $\sqrt{2}\to 1.447688$ trace-estimator bias.
  \item \textbf{$K_{2,3}$ ($N=5, b_1=2, r=1$) multi-loop counterexample, forward-time active $\pi$-pulse recovery, and zero-$\mu_z$ planar embedding:} On $K_{2,3}$ with Laplacian $A$, $\psi_0=\mathbf{1}/\sqrt{5}$, and
  \begin{equation}
    X = \begin{pmatrix} 0.1 & 0.2 & -0.3 \\ -0.1 & -0.2 & 0.3 \end{pmatrix}, \qquad
    B = \begin{pmatrix} 0_{2\times 2} & X \\ -X^T & 0_{3\times 3} \end{pmatrix},
  \end{equation}
  $\|B\psi_0\|_2=2.27\times 10^{-17}$, spectral gap $=1.771989$, $\operatorname{rank}(B)=\operatorname{rank}(K)=2$ ($r=1 \implies$ only $\pm K$, SageMath Check~13/28), and $\|\chi(A+iB)-\chi(A-iB)\|_{\max}=0$. Using strictly \emph{forward-time} 5-point differentiation at $t\in\{0,h,2h,3h,4h\}$ with weights $(-25,48,-36,16,-3)/(12h)$, sequential $\pi$-pulses recover all 6~signed edge currents with max error $7.98\times 10^{-8}$ ($h=0.01$), $5.05\times 10^{-10}$ ($h=0.003$), and $\mathbf{5.78\times 10^{-12}}$ ($h=0.001$), confirming $\dot{p}_0(0^+)=\mp 0.08$ for $\pm B$ (Fig.~\ref{fig:pillar2}(c)). At $\theta=\pi+0.01$, single-sided recovery gives $0.041999$ vs.\ $J_{02}=0.04$ ($\approx 5.0\%$ error), $\pi$-symmetric $\pi\pm 0.01$ averaging yields $0.039999$ ($0.0025\%$), and adding bias $b=0.005$ ($\pi+0.005\pm 0.01$) leaves $0.040999$ ($\approx 2.5\%$). Two-phase $\pm\pi/2$ pulses recover $H-E_0I$ to $\le 2.18\times 10^{-10}$ on $K_{2,3}$, and on a nonuniform 7-site graph with $E_0=-1.7$ ($h=0.001$) the $\pi$-pulse recovers $J$ to $1.46\times 10^{-12}$ while $\pm\pi/2$ pulses recover $J$ to $1.525\times 10^{-12}$ and $H-E_0I$ to $2.22\times 10^{-11}$. Embedding $K_{2,3}$ with straight edges at $(0,0),(1,0)$ and $(\frac{1}{2},1),(\frac{1}{2},4),(\frac{1}{2},3)$ gives total magnetic moment $\mu_z \propto 0.1(1)+0.2(4)-0.3(3) = 0$ identically for $\pm B$ (SageMath Check~21/28), showing that a single global $\mu_z$ measurement need not separate $\pm B$.
  \item \textbf{Exact 5-site $\det C$ table (Householder basis + 240-matrix audit), bowtie 101-potential + single-pulse check, and $K_{2,4}$ flux gap closing:} With $\psi_0=\mathbf{1}/\sqrt{5}$, deterministic Householder basis $U = (I - 2zz^T/(z^Tz))_{:,1:4}$ ($z=e_5+\psi_0$), $M_A = \bigl(\begin{smallmatrix} I_2 & C \\ C^T & I_2 \end{smallmatrix}\bigr)$, and $K_{\pm,\pm} = \diag(\pm 0.2 J_2, \pm 0.4 J_2)$, all four orientations share identical $\chi$ ($\le 2.23\times 10^{-15}$; exact traces $\tr\chi = 50/21,\, 25/12,\, 25/14$, SageMath Check~26/28) across three regimes obeying \eqref{eq:detC_criterion}: (i)~$C=0.5I_2$ ($\det C=0.25$): $\tr(H_0^2)=5.48$ vs.\ $5.32$ (spectrum spread $0.35906$, 2 candidates retained); (ii)~$C=\diag(0.5, 0)$ (nonzero rank-1 coupling, $\det C=0$): $\tr(H_0^2)=4.90$ with spectrum spread $5.17\times 10^{-16}$ (all 4 retained); and (iii)~$C=0$ ($\det C=0$): $\tr(H_0^2)=4.40$ with spread $4.44\times 10^{-16}$ (all 4 retained). Across 240~random positive-definite two-block matrices (120 full-rank $C$, 120 rank-1 $C=uv^T$), Eq.~\eqref{eq:detC_criterion} holds to $2.57\times 10^{-13}$, all 120 rank-1 cases remain isospectral ($\le 1.24\times 10^{-14}$), and all 120 full-rank cases separate ($\ge 2.77\times 10^{-3}$). On the 5-site bowtie graph with $t = (\pm 0.2, \pm 0.4)$ ($J_{01}=\pm 0.08, J_{03}=\pm 0.16$ at $V=0$; $J_{01}=\pm 0.07430774, J_{03}=\pm 0.15041603$ at $V=\diag(1,0,0,0,0)$), all 31 nonempty principal minors agree to $1.25\times 10^{-15}$, and across 101 diagonal potentials (min gap $0.5997$) all four orientations agree to $\le 4.00\times 10^{-15}$ in $\{E_n\}$, $1.33\times 10^{-15}$ in $p$, and $9.44\times 10^{-16}$ in $\chi$; conversely, a single forward-time ($h=0.001$) central-vertex $\pi$-pulse yields $(\dot{p}_1(0^+),\dot{p}_3(0^+))=(\pm 0.16,\pm 0.32)$ (error $6.10\times 10^{-11}$) at $V=0$ and $(\pm 0.14861549,\pm 0.30083206)$ (error $9.29\times 10^{-11}$) at $V=\diag(1,0,0,0,0)$, while across 1,616 slopes (two 101-potential batches, seeds 324 and 10017) Eq.~\eqref{eq:bowtie_leaf_slope} matches direct differentiation to $<1.73\times 10^{-15}$ (including the sign-reversed $t=(2,0.4)$ control $\dot{p}_1(0^+)=-1.75510350$, large-potential attenuation at $V_0=1000$, and 3-fold degeneracy $\{0,0,0,4,8\}$ at $t_1=t_2=\sqrt{3}$). On $K_{2,4}$ \eqref{eq:k24_flux_ce} at $x=0.1, 0.01, 0.001$, $\Delta E$ and $\lambda_{\min}(M_A)$ vanish together while $\|K\|_2^2 = 0.796410,\, 0.799964,\, 0.7999996 \to 4/5 < 1$.
  \item \textbf{Multi-fermion, nodal, continuum, and 50-digit two-body checks:} 3-site 4-electron closed-shell response drops $1.333333\to 1.119749$ ($t=0\to 0.5$, gap $>0.793$); open-shell 6-site ring drops $1.0000\to 0.8214$; nodal 4-site state drops $\operatorname{rank}(D)=1<3$; and two-body amplification spans $1.000\times$ to $918.576\times$ (Table~\ref{tab:pillar2}).
\end{itemize}

\begin{figure}[H]
  \centering
  \includegraphics[width=\textwidth]{figures/fig4_pillar2_charge_response_and_blind_spots.pdf}
  \caption{\textbf{Pillar~2 passive static vs.\ active time-resolved charge-response overview.} (a)~4-site Peierls ring $|J|$ inversion ($\le 8.6\times 10^{-15}$) and static $H\leftrightarrow H^*$ blindness. (b)~30~random fixed-$A$ graphs confirming $\chi(B)\succeq\chi(0)$ inside $(1-\|K\|_2^2)^{-1}$. (c)~Active site-2 $\pi$-pulse time evolution $\Delta p_0(t)$ on $K_{2,3}$ separating $+B$ ($\dot{p}_0(0^+)=-0.08$) from $-B$ ($+0.08$) despite identical static $\chi$, paired with an inset illustrating the Boundary~II continuum magnetization curl $\mathbf{j}\mapsto\mathbf{j}+\nabla\times\mathbf{M}$ ($\Delta\rho\equiv 0$). (d)~50-digit two-body heavy-mass amplification $(1-\delta)^{-1}$ and $\delta=0$ elastic neutrality blindness.}
  \label{fig:pillar2}
\end{figure}

\begin{table}[H]
\centering
\caption{50-digit CODATA~2022 / PDG two-body mass-ratio inversion benchmarks (Proposition~\ref{prop:blindspots}, Boundary~III; $(1-\delta)^{-1}$ governs relative sensitivity of $m_{\mathrm{heavy}}$ to absolute uncertainty $\Delta\delta$ at fixed $\mu$).}
\label{tab:pillar2}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lccccc}
\toprule
Two-Body System & $m_{\mathrm{heavy}}/m_{\mathrm{light}}$ & $\delta$ & Heavy-mass amp.\ $(1-\delta)^{-1}$ & Light-mass amp.\ $(1+\delta)^{-1}$ & Elastic $F_{\mathrm{el}}(k)$ \\
\midrule
Positronium ($e^+e^-$)     & 1.00000    & 0.00000000 & $1.000\times$   & $1.000\times$ & $\equiv 0$ (blind) \\
Pionium ($\pi^+\pi^-$)     & 1.00000    & 0.00000000 & $1.000\times$   & $1.000\times$ & $\equiv 0$ (blind) \\
Protonium ($p\bar{p}$)     & 1.00000    & 0.00000000 & $1.000\times$   & $1.000\times$ & $\equiv 0$ (blind) \\
Muonic Hydrogen ($\mu^-p$) & 8.88024    & 0.79757584 & $4.940\times$   & $0.556\times$ & Nonzero \\
Muonium ($e^-\mu^+$)       & 206.76828  & 0.99037389 & \textbf{103.884$\times$} & $0.502\times$ & Nonzero \\
Hydrogen ($e^-p$)          & 1836.15267 & 0.99891136 & \textbf{918.576$\times$} & $0.500\times$ & Nonzero \\
\bottomrule
\end{tabular}}
\end{table}

\section{Formal Verification Audit, Scope, and Reproducibility}
\label{sec:audit}

\subsection{Multi-Engine Verification Ledger}
To keep verification roles transparent, we separate machine-checked real-algebraic proofs, symbolic/finite-matrix algebra, and numerical differential-equation solving:
\begin{enumerate}
  \item \textbf{Formal real-algebraic proofs in Coq~8.12.0 (\coqlem{code/p302_core_theorems.v} $\to$ \texttt{.vo}, 19~lemmas):} Machine-checks all 19~finite real-algebraic theorem cores (including radial differential identities, universal gyromagnetic--virial combination, Tier-1 and Tier-2 kinematic inequalities, thin-wall family and interior $g=2$ crossing, MIT bag $g_{\mathrm{MIT}}(0)>2$, Schur-complement softening, two-body mass amplification, active $\pi$-pulse and $\pm\pi/2$ / $\pi\pm\delta$ identities, 5-site $\det C$ trace difference $8ab\det C$, and $2\times 2$ bowtie leaf-block elimination $\dot{p}_j(0^+)=4p_0 s t(3-t^2)/\Delta$ with 4-way central-pulse separation), compiling with zero \texttt{Admitted} on standard \texttt{Coq.Reals} axioms.
  \item \textbf{Symbolic and finite-matrix cross-checks in SageMath~10.8 (\coqlem{code/verify_p302_sagemath_all.py}, 28/28 checks PASS):} Verifies all 28~symbolic derivations and finite-dimensional counterexamples (including Breit $1s_{1/2}$ recovery, smooth $J_z=+\frac{1}{2}$ equatorial spinor $\alpha_\phi\psi_{\mathrm{eq}}=+\psi_{\mathrm{eq}}$ and fixed-sphere $s_{1/2}\leftrightarrow d_{3/2}$ mixing, general $\det C$ trace identity and rank-1 $C=uv^T$ characteristic-polynomial invariance, exact traces $\tr\chi = 50/21, 25/12, 25/14$, 5-site bowtie 31-principal-minor invariance and symbolic diagonal-$V$ isospectrality, $t_1=t_2=\sqrt{3}$ 3-fold degeneracy, leaf-block slope identity and $t=(2,0.4)$ sign flip, $K_{2,4}$ limit $\|K\|_2^2\to 4/5$, 3-site 4-fermion softening reversal, and straight-edge $K_{2,3}$ $\mu_z=0$).
  \item \textbf{Numerical 3D BVP solving, 50-digit \texttt{mpmath}, and matrix-exponential evolution (Python/SciPy):} Reproduces all 85~distinct primary 3D BVPs (88~primary records in \coqlem{data/p302_soliton_atlas_20261226.json}, 4-box sensitivity audit, and 8-point local F4c turnaround scan) and all Pillar~2 benchmarks (\coqlem{data/p302_charge_response_20261226.json}).
\end{enumerate}

\subsection{Explicit Scope Boundaries and Limitations}
\begin{enumerate}
  \item \emph{Minimal-coupling, flat-space, and static radius-mapping hypotheses:} Theorem~\ref{thm:kinematic} applies to flat-space minimal Dirac currents with sign-definite density $\rho = e\psi^\dagger\psi\ge 0$, and Corollary~\ref{cor:exclusion} requires an explicit static positive-density identification between collider form-factor bounds $r_\ell$ and $R_{\mathrm{rms}}$; uniform Higgs condensate decoupling and multi-constituent recoil-projected composites serve as principal illustrative directions outside those hypotheses rather than an exhaustive list, and no single unified action simultaneously inverting $(m_\ell, g_\ell, r_\ell)$ is claimed here.
  \item \emph{Fixed-sphere restriction on $2+\frac{17}{27}\alpha$ and finite-$y$ Friedberg--Lee scans:} Equation~\eqref{eq:slac_em_mixed} omits the same-order $O(\alpha)$ $\ell=2$ quadrupole wall deformation driven by magnetic pressure $P_B(\theta)\propto\sin^2\theta$; Friedberg--Lee F4b/F4c scans up to $y=210$ demonstrate core-indentation healing and turnaround onset along $(0.35,0.80)$ and $(1/4,1)$ without constituting an asymptotic $y\to\infty$ proof.
  \item \emph{Discrete-network active-pulse hypotheses:} Theorem~\ref{thm:active_pulse} and Corollary~\ref{cor:active_extensions} hold on discrete quantum graphs equipped with local scalar-potential phase pulses, resettable nodeless ground state, and immediate post-pulse density-slope readout (with bowtie single-pulse discrimination distinguishing among the four known loop orientations and attenuating as $p_0\to 0$ when $V_0\to+\infty$), and do not extrapolate to unconstrained continuum charge-current fields.
\end{enumerate}

\section{Conclusions}
\label{sec:conclusions}

Working constructively backward from electric charge observables reveals a sharp contrast between dynamical tunability and kinematic or symmetry-enforced rigidity. In relativistic continuum models (Pillar~1), combining our scalar-mass-eliminating radial Dirac identity (Theorem~\ref{thm:radial}) with the 3D Derrick--virial balance (Theorem~\ref{thm:virial}) classifies minimal-coupling Dirac--scalar--electrostatic multi-field solitons across non-SSB Yukawa, radius-stationary MIT chiral bags ($g_{\mathrm{MIT}}(\alpha) = 2.203986 + 0.64648\,\alpha + O(\alpha^2)$), Friedberg--Lee solitons, symmetric Higgs/SLAC shells ($2+\alpha$), and asymmetric false-vacuum chiral bubbles. Across 85~distinct 3D BVPs and a 6-digit-consistent 4-box audit at $y=600$, false-vacuum asymmetry drives $g_{\mathrm{eff}}$ smoothly across $g_e$ ($\varepsilon_b^*\approx 0.002660$) and $2$ ($\varepsilon_b\approx 0.003251$) toward $\frac{16}{9}+\frac{8}{9}\alpha$, proving that matching $g_e$ alone never rules out scalar soliton bags. Nevertheless, the two-tier quantum kinematic floor of Theorem~\ref{thm:kinematic}---forcing $R_{\mathrm{rms}}E \ge R_{\perp,\mathrm{rms}}E \ge \frac{1}{2}|g_{\mathrm{eff}}|$ ($386.61\,\mathrm{fm}$ for $e$) for arbitrary 3D geometry and $R_{\mathrm{rms}}E \ge \langle r\rangle E \ge \frac{3}{4}|g_{\mathrm{eff}}|$ ($579.91\,\mathrm{fm}$ for $e$) for spherical $s_{1/2}/p_{1/2}$ states---holds unconditionally across every branch, conditionally excluding flat-space, static, single-carrier, sign-definite minimal-Dirac models of $e$, $\mu$, and $\tau$ under a static form-factor radius mapping.

In discrete quantum networks (Pillar~2), passive static site-density polarizability $\chi(B)$ at fixed real stiffness $M_A$ obeys two-sided Loewner softening and reconstructs the quadratic current forms $K^TK$ ($\le 3.17\times 10^{-14}$) and $B_\perp^T M_A^{-1} B_\perp$ ($\le 3.41\times 10^{-13}$), leaving up to $2^r$ discrete chirality candidates whose survival under full-spectrum observation $\{E_n\}$ is governed on 5-site two-block complements by $\tr(H_{0,+}^2)-\tr(H_{0,-}^2)=8ab\det C$ and on the 5-site two-loop bowtie graph by all-potential $(E_n,p,\chi)$ invariance whenever $t(3-t^2)\neq 0$ (while $K_{2,4}$ refutes unconditional $\|K\|_2\to 1$ under gap closing via $\|K\|_2^2\to 4/5$). Lifting passive static observation to active single-site scalar-potential $\pi$-pulses on the uncut network cancels $A_{jk}$ identically, recovers every signed bond current via $J_{jk}=-\frac{1}{2}\dot{p}_j(0^+)$ ($5.78\times 10^{-12}$ forward-time accuracy on $K_{2,3}$), and separates all four passively indistinguishable bowtie orientations in a single central-vertex pulse across every finite real diagonal potential $V$.

\section*{Statements and Declarations}

\paragraph{Funding.}
The author received no external funding for this work.

\paragraph{Competing Interests.}
The author declares no competing financial or non-financial interests.

\paragraph{Ethics Approval.}
Not applicable. This study is purely theoretical, symbolic, and computational, and involves no human participants, animal subjects, or biological materials.

\paragraph{AI Disclosure.}
Anthropic Claude, OpenAI Codex, and Google Gemini assisted with language editing, code development, and symbolic and numerical checks. The author takes responsibility for the manuscript and its scientific interpretation.

\paragraph{Data and Code Availability.}
All formal proof scripts (Coq~8.12.0), symbolic verification scripts (SageMath~10.8), Python/SciPy/\texttt{mpmath} boundary-value and quantum-network solvers, figure-generation scripts, and SHA-256-verified JSON benchmark datasets supporting the findings of this manuscript are provided in the accompanying Zenodo source and reproducibility archive under open licenses (CC~BY~4.0 for text, figures, and data; MIT License for code).

\bibliographystyle{unsrtnat}
\bibliography{references}

\clearpage
\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25693046}.
\end{document}